\documentclass[11pt,oneside]{amsart}
\usepackage{amssymb,amsmath,amsthm,array}
\usepackage[textwidth=6in,textheight=8.7in,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\Th}{\Theta}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ang}[2]{\langle #1,#2\rangle}

\hypersetup{pdfauthor={Ryo Nishimura},
pdftitle={Characterizing intermediate Jacobians of cubic threefolds by the Gauss map: the E6 root graph and theta divisors that are sums of two surfaces},
pdfsubject={Characterizations of intermediate Jacobians of smooth cubic threefolds among principally polarized abelian varieties (Schottky-type problem): difference graph of a Gauss fibre equal to the graph of the 72 roots of E6; rank test on four points of a Gauss fibre; decomposable theta divisors Theta = S + T in dimension five; rank stratification 27 points and 45 lines},
pdfkeywords={cubic threefold, intermediate Jacobian, Schottky problem, theta divisor, Gauss map, root system E6, Fano surface of lines, decomposable theta divisor, difference graph, principally polarized abelian fivefold}}

\begin{document}

\title[Cubic threefolds, the Gauss map and $E_6$]{Characterizing
intermediate Jacobians of cubic threefolds by the Gauss map: the $E_6$
root graph and theta divisors that are sums of two surfaces}

\author{Ryo Nishimura}
\email{rrnishimura@gmail.com}

\date{24 December 2026}


\begin{abstract}\emergencystretch=1.5em
We prove two characterizations of the intermediate Jacobians of smooth
cubic threefolds among indecomposable principally polarized abelian
varieties $(A,\Theta)$, a problem of Schottky type, by a general fibre
of the Gauss map of the theta divisor, and a classification of the
theta divisors in dimension five which are sums of two surfaces.
(1) In dimension five, $(A,\Theta)$ is the intermediate Jacobian of a
smooth cubic threefold if and only if the graph of equal differences
on a general Gauss fibre is the graph of the $72$ roots of $E_6$, two
roots being joined when their inner product is one. This is the
counterpart for cubic threefolds of the Johnson graph criterion for
Jacobians of curves. The proof shows that the graph forces a triple
point of $\Theta$ and then uses the theorem of Casalaina-Martin.
(2) In dimension $g\ge5$, $(A,\Theta)$ is the intermediate Jacobian of
a smooth cubic threefold if and only if a general Gauss fibre contains
four points such that, for the local inverses $x_0,\dots,x_3$ of the
Gauss map through them and $M=\sum dx_i$, both $M$ and $3\,dx_0-M$
have rank two. (3) In dimension five, if the theta divisor is
decomposable as a sum $\Theta=S+T$ of two irreducible surfaces, then
$(A,\Theta)$ is a Jacobian of a curve or the intermediate Jacobian of
a smooth cubic threefold, where $\Theta=S-S$ for the Fano surface of
lines $S$; no assumption on the cohomology classes of $S$ and $T$ is
made. The proof of (2) rests on (3). For cubic threefolds we also determine, for every linear combination with constant coefficients of the differentials of the $72$ local inverses, its rank at a general hyperplane, in terms of the $27$ lines of a cubic surface and the Weyl group $W(E_6)$: rank two at $27$ points of $\PP^5$, rank at most three on $45$ lines, rank four elsewhere.
\end{abstract}

\maketitle

\section*{Statement on the use of AI}

This manuscript was generated by artificial intelligence: the
mathematical ideas, the statements, the proofs and the text were
produced by large language models (Claude, Anthropic; ChatGPT, OpenAI)
under the direction of the author. After the companion manuscripts
\cite{GR,GT} on Jacobians and on their tropical limits, the author
asked which other varieties are characterized by a graph on a fibre of
the Gauss map. The criterion by the roots of $E_6$ resulted from that
request, and the criterion by four points of a fibre was obtained
later, by different methods.

The arguments have undergone repeated AI-assisted checks. Results
quoted from the literature, in particular from recent preprints, are
used as stated there. Nothing has been verified independently by a
mathematician. The author claims no credit for the results and makes
no priority claim; the manuscript is made available so that it can be
examined. To help readers assess the proofs, a one-page guide follows
the table of contents.

\setcounter{tocdepth}{1}
\clearpage
\tableofcontents
\clearpage

\section*{A guide to the proofs}
\enlargethispage{2\baselineskip}
For a reader who wishes to form a first opinion on the proofs, this
page says how each main result is proved and which steps carry the
weight. A \emph{sheet} is a local inverse of the Gauss map of
$\Theta$ over a general hyperplane, and a \emph{Gauss fibre} is the
set of their values. The two parts are independent, except that
Part~\ref{part:four} uses the classical description of the fibre for
a cubic threefold (Proposition~\ref{prop:cubic}).

{\small
\medskip\noindent\textbf{Theorem~\ref{thm:main} (the graph of the
roots).} For a cubic threefold $\Theta=S-S$ with the Fano surface $S$
\cite{CG,Be}; the $72$ points of a fibre are the differences of skew
lines among the $27$ lines of a hyperplane section, and the numbers of
equal differences are found by enumeration over the roots
(Proposition~\ref{prop:cubic}). The converse has four steps.
(i)~\emph{Additive form} (Proposition~\ref{prop:additive}): the sum of
the differences of a sheet and its $20$ neighbours is invariant, so it
descends to $\Theta$ (Lemma~\ref{lem:descentcubic}); the differentials of the
sheets then form an eigenvector of the Laplacian of the graph, and the
eigenvalues other than $10$ are excluded by parity and by a count.
Hence $x_\alpha=\varepsilon+\varphi(\alpha)$ with $2\varepsilon=0$.
(ii)~\emph{Reduced divisors} (Lemma~\ref{lem:reduced}): an effective divisor in the class of $\Theta|_\Theta$ is reduced; the proof uses the positivity of classes of effective cycles and the factoriality of $\Theta$, which needs dimension five and isolated singular points. (iii)~\emph{One singular point}
(Lemma~\ref{lem:onlyeps}): passing through a singular point propagates
along the graph. (iv)~\emph{No double point}
(Proposition~\ref{prop:nodouble}): the degree of the Gauss map is
$48$ less than for a smooth theta divisor, and by Teissier's formula
this number is $\mu^{(5)}+\mu^{(4)}$ at $\varepsilon$; a case
distinction by the corank and the order of the singularity shows that
a double point cannot lose $48$. This is the longest argument of
Part~\ref{part:graph} and the one to read first; its last case
compares $48$ with $36$. A point of multiplicity three gives a cubic threefold or a hyperelliptic Jacobian by Casalaina-Martin \cite{CM}, and the Gauss map of the latter has degree $16$. Outside inputs: the degrees of the Gauss map for nonisolated singularities, from a preprint of Podelski \cite{Po}; \cite{CM}; the formulas of Teissier \cite{Te1,Te2}; the Lefschetz theorems of \cite{SGA2}.

\medskip\noindent\textbf{Theorem~\ref{thm:plus} (a second route).}
The roots are differences of $27$ summands; under a hypothesis on the monodromy an identity of three-forms
(Lemma~\ref{lem:cubicidentity}) and a statement of linear algebra
(Lemma~\ref{lem:noclifford}) give summands of rank two, and
Proposition~\ref{prop:ranktwo} concludes. Theorem~\ref{thm:main} does
not depend on this route.

\medskip\noindent\textbf{Theorem~\ref{thm:twosurfaces}
($\Theta=S+T$).} (i)~A general point of $\Theta$ has exactly six
decompositions (Proposition~\ref{lem:degree}); the upper bound is linear
algebra, the lower bound is Schreieder's \cite{SchD}, and the trace
identity \eqref{eq:trace} comes from the descent of forms.
(ii)~The twelve tangent planes form the configuration of a double six
(Lemmas~\ref{lem:six} and~\ref{lem:test}). (iii)~An inner product on
the global differentials which is invariant under the Galois group
takes few values on the summand maps (table \eqref{eq:table}); this
leaves $\|s_i\|^2\in\{2/3,\,13/12\}$, the second value contradicts a
bound for a Gram matrix, and the first gives $T=-S$ by equality in the
Cauchy--Schwarz inequality (Section~\ref{sec:inner}). The claims that
certain pairs of summand maps form one Galois orbit carry this step,
and it is the one to read first. (iv)~If $\Theta=e+S-S$, no quadric
contains all tangent planes of $S$, so $e$ is not a double point
(Section~\ref{sec:isotropic}), and \cite{CM} applies.

\medskip\noindent\textbf{Theorem~\ref{thm:foursheets} (four sheets).}
A quadruple gives $3x_0=z+(3x_0-z)$ with two maps of rank two, hence
a decomposition of $\Theta$ into two surfaces, and
Theorem~\ref{thm:twosurfaces} applies. Jacobians are excluded by the
formula for the ranks on Jacobians (Theorem~\ref{thm:jacranks}) and a
count of parities. On a cubic threefold the quadruple is explicit:
four differences of lines with the sum $3E_1$ minus a hyperplane
section (Section~\ref{sec:fourproof}).

\medskip\noindent\textbf{Theorems~\ref{thm:cubicranks},
\ref{thm:support} and~\ref{thm:denominator} (ranks, support,
denominators).} These use the decomposition of the permutation
representations of $W(E_6)$ on the roots, and finite verifications on
the roots and weights of $E_6$, which are written out in Sections~\ref{sec:ranks} to~\ref{sec:denominators} so that they can be repeated.
\par}

\clearpage
\section{Introduction}\label{sec:intro}

\subsection{Graphs on a fibre of the Gauss map}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension $g$ and $X_f$ a general fibre of the Gauss map of
$\Theta$. For a number $\nu$ the \emph{difference graph} has the
vertices $X_f$, and two points are joined when their difference is the
difference of exactly $\nu$ ordered pairs of points of $X_f$. In
\cite{GR} it is shown that $(A,\Theta)$ is the Jacobian of a
nonhyperelliptic curve if and only if, for a suitable $\nu$, this
graph is the Johnson graph $J(2g-2,g-1)$, and \cite{GT} identifies the
tropical limit of this criterion.

The Johnson graph is the graph of the weights of the representation
$\Lambda^{g-1}$ of $SL_{2g-2}$, two weights being joined when their
difference is a root. The theta divisor of the intermediate Jacobian
of a smooth cubic threefold is a second case in which the Tannaka group of Kr\"amer and Weissauer is known: it is of type $E_6$ \cite{Kr0}, and by \cite{KLM}, under mild assumptions, the Fano surfaces of cubic threefolds are the only smooth subvarieties of abelian varieties with an exceptional Tannaka group. The corresponding graph is the graph $\Gamma$ of the $72$ roots
of $E_6$, two roots being joined when their inner product is one.
This paper characterizes the intermediate Jacobians of cubic
threefolds by a general Gauss fibre in two ways: by this graph, and by
a condition on four points of the fibre.

\subsection{The graph of the roots of $E_6$}
For the intermediate Jacobian of a smooth cubic threefold the
difference graph with $\nu=20$ is $\Gamma$
(Proposition~\ref{prop:cubic}). The first result is the converse.

\begin{theorem}[Theorem~\ref{thm:main}]\label{thm:intro-graph}
An indecomposable principally polarized abelian variety of dimension
five is the intermediate Jacobian of a smooth cubic threefold if and
only if the difference graph with $\nu=20$ of a general fibre of the
Gauss map of its theta divisor is the graph $\Gamma$ of the roots of
$E_6$.
\end{theorem}

The first step of the proof is that of \cite{GR}: the points of a
general Gauss fibre are $\varepsilon+\varphi(\alpha)$ for a
homomorphism $\varphi$ of the root lattice and a point $\varepsilon$
of order two (Proposition~\ref{prop:additive}). From here the proof
differs from that of \cite{GR}. We show that effective divisors on
$\Theta$ in the class of $\Theta|_\Theta$ are reduced, so that two
translates of $\Theta$ are not tangent along a divisor
(Lemma~\ref{lem:reduced}); with the additive form this shows that
$\varepsilon$ is the only singular point of $\Theta$
(Lemma~\ref{lem:onlyeps}); and a local analysis shows that the $48$
points by which the degree of the Gauss map falls short of $120$
cannot be lost at a double point (Proposition~\ref{prop:nodouble}).
So $\varepsilon$ is a triple point, and a theorem of Casalaina-Martin
\cite{CM} applies. The proof uses the classification of the degrees
of the Gauss map on the locus of theta divisors with nonisolated
singularities in dimension five, due to Podelski \cite{Po}, which is available as a preprint.

There is a second route, closer to \cite{GR}, which uses neither the result of Podelski nor the local analysis, but still the theorem of Casalaina-Martin, and which needs a hypothesis on the monodromy: the roots are
differences of $27$ summands, the weights of the representation of
dimension $27$; the vanishing of a three-form attached to each double
six and the nonexistence of a certain Clifford module show that the
differentials of the summands have rank two; the summands then sweep
out a surface whose differences fill $\Theta$
(Proposition~\ref{prop:ranktwo}, Theorem~\ref{thm:plus}). By
Theorem~\ref{thm:main} the hypothesis always holds. For theta divisors
with ordinary singular points the degree $72$ alone leaves two
possibilities, one triple point or exactly $24$ double points
(Proposition~\ref{prop:ordinary}).

\subsection{Four points of a fibre}
The graph criterion uses all $72$ points of a fibre and the equalities
among their differences. The second criterion uses four points and
first derivatives. Over a general hyperplane $[f]$ the Gauss map has
local inverses, the \emph{sheets}; the differential of a sheet $x$ at
$[f]$ is a linear map from the tangent space of the space of
hyperplanes to $\ker f\subset T_0A$, and the differentials of
different sheets can be added.

\begin{theorem}[Theorem~\ref{thm:foursheets}]\label{thm:intro-four}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension $g\ge5$. The following conditions are equivalent.
\begin{enumerate}
\item $g=5$ and $(A,\Theta)$ is the intermediate Jacobian of a smooth
cubic threefold.
\item Over a general hyperplane there are four different sheets
$x_0,x_1,x_2,x_3$ such that, with $M=\sum_{i=0}^3dx_i$,
\[
\rk M=\rk(3\,dx_0-M)=2 .
\]
\end{enumerate}
The sheet $x_0$ can be prescribed.
\end{theorem}

On a cubic threefold the four sheets are four differences of lines
$E_1-F_i$ of a hyperplane section with $\sum F_i=E_1+(\text{hyperplane
section})$, so that $M=3\,dE_1$ and $3\,dx_0-M=-3\,dF_0$ are, up to
the factor, differentials of points of the Fano surface. The converse
rests on the following statement, in which no graph and no
monodromy group appear.

\begin{theorem}[Theorem~\ref{thm:twosurfaces}]\label{thm:intro-surfaces}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension five. If $\Theta=S+T$ for two irreducible
surfaces $S$ and $T$, then $(A,\Theta)$ is a Jacobian or the
intermediate Jacobian of a smooth cubic threefold. More precisely,
either $\Theta$ has a curve summand, or $T$ is a translate of $-S$ and
$\Theta$ has a triple point.
\end{theorem}

According to a conjecture of Pareschi and Popa \cite[Section~8.3]{PP} (see \cite[Conjecture~19]{Sch} and \cite{SchD}), theta divisors which are sums of two subvarieties of lower dimension occur only on Jacobians and on intermediate Jacobians of cubic threefolds. Schreieder proved this when one summand is a curve \cite[Theorem~1]{Sch}. For summands of minimal cohomology class in dimension five the statement is due to Casalaina-Martin, Popa and Schreieder \cite[Theorem~B]{CMPS}.
Theorem~\ref{thm:intro-surfaces} makes no assumption on the classes of
$S$ and $T$. Its proof uses the six decompositions of a general point
of $\Theta$ \cite{SchD}, an inner product on the differentials of the
summands which is invariant under the Galois group of the Gauss map,
and the theorem of Casalaina-Martin on triple points \cite{CM}.

For cubic threefolds we then determine the ranks of all linear
combinations of the differentials of the sheets. They span a space
$\cV$ of dimension six, the reflection representation of $W(E_6)$.
Here an element of $\cV$ is a combination with constant coefficients,
and its \emph{generic rank} is its rank at a general hyperplane. The
coefficients are fixed before the hyperplane: at one fixed general
hyperplane the combinations of rank at most three form a quartic
hypersurface of $\PP(\cV)$, the zero set of the determinant, whereas
the following theorem describes the combinations for which the rank
drops at every hyperplane.

\begin{theorem}[Theorems~\ref{thm:cubicranks}, \ref{thm:support}
and~\ref{thm:denominator}]\label{thm:intro-ranks}
On the intermediate Jacobian of a smooth cubic threefold the combinations of generic rank two form $27$ points of $\PP(\cV)=\PP^5$, the directions of the weights of the representation of dimension $27$; the combinations of generic rank at most three form the $45$ lines through three of these points; all others have generic rank four. No combination of at most three sheets has generic rank two. A sheet is an ordered sum of two elements of rank two of the rational span of the sheets in exactly twelve ways, with the denominator three, whereas on a Jacobian of genus five
the denominator is two.
\end{theorem}

So among the tests which ask for a combination of sheets with constant
integral coefficients, of generic rank two, whose difference from a
multiple $k\,dx_0$ of a sheet again has generic rank two, neither the
number four of sheets nor the multiple $k=3$ in
Theorem~\ref{thm:intro-four} can be lowered.

Two statements proved on the way hold in every dimension. If
$\Theta=S+T$ with $\dim S=p$ and $\dim T=g-1-p$, the addition map
$S\times T\to\Theta$ has degree exactly $\binom{g-1}{p}$
(Proposition~\ref{lem:degree}); the lower bound is due to Schreieder
\cite{SchD}, and the upper bound is obtained from an inner product on
the differentials which is invariant under the Galois group. And the
existence of such a decomposition can be tested on finitely many
integral combinations of the sheets of one general fibre, with an
explicit bound for the coefficients (Theorem~\ref{thm:detection}).

\subsection{Comparison with curves}
The following table summarizes the correspondence with the case of
curves.

\medskip
\begin{center}
\begin{tabular}{lll}
 & curves \cite{GR} & cubic threefolds\\ \hline
graph of the Gauss fibre & Johnson graph & roots of $E_6$\\
summands & $2g-2$ points of a curve & $27$ lines\\
subvariety & curve, $\Theta=W_{g-1}$ & Fano surface, $\Theta=S-S$\\
rank of the summands & one & two\\
splittings of a sheet, $g=5$ & denominator two & denominator three
\end{tabular}
\end{center}
\medskip

\subsection{Organization}
Part~\ref{part:graph} contains the graph criterion. Sections
\ref{sec:weights} to~\ref{sec:converse-first} contain the graph, the
cubic threefold and the additive form of the fibre, and
Section~\ref{sec:triple} the proof of Theorem~\ref{thm:main}.
Sections~\ref{sec:surfaces} and~\ref{sec:rankW} give the second route,
and Sections~\ref{sec:open} and~\ref{sec:further} the ramification
and some further structures. Part~\ref{part:four} contains the
criterion by four sheets. Sections~\ref{sec:statements}
to~\ref{sec:isotropic} prove Theorem~\ref{thm:twosurfaces},
Section~\ref{sec:ranks} determines the ranks,
Section~\ref{sec:fourproof} proves Theorem~\ref{thm:foursheets}, and
Section~\ref{sec:denominators} treats the splittings of a sheet. The
tropical counterparts of these results, and the corresponding
criterion for hyperelliptic Jacobians, are the subject of the sequels
\cite{N4,N5}.

Several statements about the roots and weights of $E_6$ and about the
Weyl group are verified by enumeration. In
Part~\ref{part:graph} the space of hyperplanes is written $\PP(V)$
with $V=W^*$ and $W=T_0A$; in Part~\ref{part:four} it is written
$\PP(W^*)$, and $\cV$ denotes the span of the differentials of the
sheets.

\part{The graph of the roots of $E_6$}\label{part:graph}

\section{The graph as a graph of weights}\label{sec:weights}
Let $X_f$ be a general fibre of the Gauss map of the theta divisor
$\Theta$ of $(A,\Theta)$, and $n_f(\delta)$ the number of pairs
$(x,y)\in X_f\times X_f$ with $x-y=\delta$. For a number $\nu$ the
difference graph has the vertices $X_f$, and $x,y$ are joined when
$n_f(x-y)=\nu$. On the Jacobian of a nonhyperelliptic curve $C$ the fibre over a
hyperplane $H$ consists of the points
$x_S=\sum_{i\in S}p_i$, where $H\cdot C=p_1+\dots+p_{2N}$, $N=g-1$, and
$S$ runs through the subsets with $N$ elements. So the fibre is the
image of the set of the weights of the representation
$\Lambda^N$ of $SL_{2N}$ under an additive map, the weight $e_S$ going
to $x_S$; two points have the difference $p_i-p_j$ exactly if their
weights differ by the root $e_i-e_j$, and each root occurs as the
difference of $\nu=\binom{2N-2}{N-1}$ pairs of weights. The Johnson
graph is the graph of the weights of $\Lambda^N$ in which two weights
are joined when their difference is a root.

This description makes sense for any reductive group $G$ and any
representation: the vertices are the weights of the representation,
or the weights in one orbit of the Weyl group, and two weights are
joined when their difference is a root. By the work of Kr\"amer and
Weissauer \cite{KW,Kr1} the theta divisor of a principally polarized abelian
variety has a Tannaka group and a representation of it, and the
points of a general Gauss fibre correspond to weights. The question is
for which pairs of a group and a representation the graph of weights
occurs as a difference graph, and whether it determines the abelian
variety, as the Johnson graph does.

\section{The cubic threefold}\label{sec:cubic}
Let $Y\subset\PP^4$ be a smooth cubic threefold, $A$ its intermediate
Jacobian, of dimension five, and $S\subset A$ its Fano surface of
lines, embedded by the Albanese map. We use the following classical
facts \cite{CG,Be}; for (d) see \cite[Theorem~9 and its proof]{Kr0}:
\begin{enumerate}
\item[(a)] the projectivized tangent space $\PP(T_0A)$ is the space
$\PP^4$ of $Y$, and the tangent plane of $S$ at the point $s$ of a
line $\ell_s$ is the line $\ell_s$ itself;
\item[(b)] the theta divisor is $\Theta=S-S$, and the map
$S\times S\to\Theta$, $(s,t)\mapsto s-t$, has degree six;
\item[(c)] for three lines in a plane the sum of their points in $A$
is a constant;
\item[(d)] the monodromy of the $27$ lines on the hyperplane sections
of $Y$ is the full Weyl group $W(E_6)$.
\end{enumerate}
Let $H$ be a general hyperplane. The cubic surface $Y\cap H$ contains
$27$ lines, with the points $s_1,\dots,s_{27}$ of $S$. They correspond
to the weights $\lambda_1,\dots,\lambda_{27}$ of the representation
of dimension $27$ of $E_6$, in such a way that two lines are skew
exactly if $\lambda_i-\lambda_j$ is a root, and three lines lie in a
plane exactly if their weights have the sum zero. Each weight has $16$
such neighbours, each root is the difference of six pairs of weights,
and the graph of the weights is the Schl\"afli graph.

\begin{proposition}\label{prop:cubic}
Let $H$ be a very general hyperplane.
\begin{enumerate}
\item[(i)] There is an injective homomorphism $\varphi$ from the root
lattice of $E_6$ to $A$ with $s_i-s_j=\varphi(\lambda_i-\lambda_j)$
for all $i,j$.
\item[(ii)] The fibre of the Gauss map of $\Theta$ over $H$ consists
of the $72$ points $x_\alpha=\varphi(\alpha)$, $\alpha$ a root of
$E_6$.
\item[(iii)] For two different roots $\alpha,\beta$ the number of
pairs of points of the fibre with the difference $x_\alpha-x_\beta$ is
$20$, $8$, $2$, $1$ for $(\alpha,\beta)=1,0,-1,-2$. So the difference
graph with $\nu=20$ is the graph of the roots of $E_6$ in which two
roots are joined when their difference is a root. It has $72$
vertices, every vertex has $20$ neighbours, and its eigenvalues are
$20$, $10$, $2$, $-2$, $-4$ with the multiplicities $1$, $6$, $20$,
$30$, $15$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The differences $\lambda_i-\lambda_j$ generate the root lattice,
and the relations between the weights are generated by the sums of the
triples in a plane. By (c) the map $\lambda_i\mapsto s_i-c$, with
$3c$ the constant of (c), respects these relations, so it extends to
a homomorphism of the lattice of weights, and $\varphi$ is its
restriction. Its kernel is locally constant in $H$ outside countably
many proper analytic subsets, so for very general $H$ it is invariant
under the monodromy. By (d), and as $W(E_6)$ acts irreducibly on the
root lattice tensored with the rational numbers, the kernel is zero or
of finite index. In the second case all differences $s_i-s_j$ would be
torsion points, hence constant in $H$, which is not the case.

(ii) By (a) and (b) the tangent hyperplane of $\Theta$ at a general
point $s-t$ is the span of the lines $\ell_s$ and $\ell_t$. So the
fibre over $H$ consists of the points $s_i-s_j$ for the ordered pairs
of skew lines in $Y\cap H$. These are $27\cdot16=432$ pairs, with the
differences $\varphi(\alpha)$, each root six times, in accordance with
(b).

(iii) By (i) the number of pairs with the difference
$x_\alpha-x_\beta$ is the number of pairs of roots with the difference
$\alpha-\beta$. If $(\alpha,\beta)=1$, then $\gamma=\alpha-\beta$ is a
root, and $\gamma=\alpha'-\beta'$ exactly for the $20$ roots $\beta'$
with $(\gamma,\beta')=-1$. The other numbers and the eigenvalues are
found by enumeration of the $72$ roots.
\end{proof}

That the Tannaka group of the Fano surface is $E_6$, with the
representation of dimension $27$, and that the Gauss map of $\Theta$ has degree $72$, is due to Kr\"amer \cite{Kr0}; the proposition adds the positions of the points of the fibre in $A$ and the multiplicities of their differences. By (i), (ii) and (d) the monodromy group of the Gauss map of $\Theta$ is $W(E_6)$, acting on the roots. The counts in (iii) involve finitely many elements of the root lattice, and $\varphi$ is injective on them for all $H$ in a dense open set; so (ii) and (iii) hold for a general hyperplane.

The eigenvalue $10$ belongs to the linear functions on the roots: the
sum of the $20$ neighbours of a root $\alpha$ is $10\alpha$. In \cite{GR} the corresponding eigenspace of the Johnson graph is what
shows that a labelling of a Gauss fibre by the vertices of the graph
is additive.

\begin{remark}[The summands of a cubic threefold]\label{rem:explicit}
For a cubic threefold the differentials $M_i$ of the $27$ sheets of
the Fano surface, which are used from
Section~\ref{sec:converse-first} on, can be written down. Let $F$ be
the cubic form on $W$, let $H=\ker f$, and let $L\subset H$ be the
plane of a line $\ell_i$ of $Y\cap\PP(H)$. For $w\in W$ the derivative
$\partial_wF$ restricts to a quadratic form on $L$ which depends only
on the class of $w$ in $W/L$, and for a general line this gives an
isomorphism $W/L\to\operatorname{Sym}^2L^*$. Under it the linear form
induced by $f$ on $W/L$ becomes an element
$\tilde f_i\in\operatorname{Sym}^2L$, a symmetric map $L^*\to L$, and a
first order computation with the tangent bundle theorem of Clemens and Griffiths \cite{CG} gives
\[
M_i=c_i\,\frac{\tilde f_i}{\operatorname{disc}\tilde f_i}
\colon H^*\to L\subset H ,
\]
with factors $c_i$ which depend on the line and not on $f$. So $M_i$
has rank two with the image $L$. For three lines in a plane the three
maps $\tilde f_i/\operatorname{disc}\tilde f_i$ are linearly
dependent, and the $45$ relations $M_i+M_j+M_k=0$ determine the
factors $c_i$ up to a common one.
\end{remark}

\begin{remark}
The same holds for the Fano surface itself. The points $s$ of $S$
whose tangent plane lies in $H$ are $s_1,\dots,s_{27}$; the difference
$s_i-s_j$ occurs six times if the two lines are skew and once
otherwise, and the difference graph with $\nu=6$ is the Schl\"afli
graph. This is the analogue of the curve $C$ in its Jacobian, where
the points with the tangent line in $H$ are $p_1,\dots,p_{2N}$ and all
differences occur once.
\end{remark}

The converse of Proposition~\ref{prop:cubic} holds: this is
Theorem~\ref{thm:main}, the main result of this part. Its proof begins with the additive form of the fibre.

\section{The first step of the converse: additive labels}\label{sec:converse-first}
The first step of the proof of the theorem on the Johnson graph
carries over. We use the notation of \cite[Section~10.3]{GR}: $X$ is a smooth
model of the Galois closure of the Gauss map
$\gamma\colon\Theta\dashrightarrow\PP(V)$, with the group $\Pi$; over a
dense open set of $\PP(V)$ all coincidences among the differences of
the points of a fibre hold identically on $X$; $W=T_0A$, and
$H=\ker f\subset W$ at a point over $[f]$. Let $R$ be the set of the roots of $E_6$ and $\Gamma$ the graph on $R$
in which $\alpha,\beta$ are joined when $(\alpha,\beta)=1$.

We recall the descent lemma of \cite[Lemmas~2.7 and~2.8]{GR}, with its
proof, since it is used throughout.

\begin{lemma}[Descent]\label{lem:descentcubic}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension $g$, let $X$ be a smooth projective model of a
finite Galois extension of the function field of $\PP(V)$, with group
$\Pi$, over which the sheets of $\Theta$ are defined, and let
$1\le p\le g-1$.
\begin{enumerate}
\item A holomorphic $p$-form on $X$ which is invariant under $\Pi$ is
zero.
\item Let $x\colon X\to A$ be a sheet and $\Pi_x$ its stabilizer. Every
holomorphic $p$-form on $X$ which is invariant under $\Pi_x$ is
$x^*\beta$ for a unique constant $p$-form $\beta\in\Lambda^pV$ on $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $X\dashrightarrow Z$ be a generically finite dominant rational
map to a smooth projective variety, Galois with group
$\Pi'\subset\Pi$. A holomorphic form on $X$ which is invariant under
$\Pi'$ is the pullback of a rational form on $Z$, because the
extension of function fields is separable; this form has no pole
along a prime divisor of $Z$, because in local coordinates in which
the map is $z=t^e$ at a general point of a divisor over it, a pole of
order $k\ge1$ of a coefficient gives a pole of order
$ek-(e-1)\ge1$ upstairs. So the form is the pullback of a
holomorphic form on $Z$, which is unique. For (1) take
$Z=\PP(V)$, which has no holomorphic forms of positive degree. For
(2) take for $Z$ a resolution $\widetilde\Theta$ of $\Theta$, with
the map induced by $x$; its group is $\Pi_x$, because the function
field of $\Theta$ is generated over that of $\PP(V)$ by the
coordinates of the point $x$. It remains to see that the restriction
$\Lambda^pV\to H^0(\widetilde\Theta,\Omega^p)$ is an isomorphism for
$1\le p\le g-1$. It is injective: a constant form $\beta$ which
vanishes on $\Theta$ satisfies $f\wedge\beta=0$ for the covectors $f$
of the tangent hyperplanes, which are dense in $V$, and $p<g$. The
two spaces have the same dimension: $\Theta$ is normal with rational
singularities \cite{EL}, so by Hodge symmetry
$h^0(\widetilde\Theta,\Omega^p)=h^p(\Theta,\cO_\Theta)$; the sequence
$0\to\cO_A(-\Theta)\to\cO_A\to\cO_\Theta\to0$ and the vanishing of
$H^i(A,\cO_A(-\Theta))$ for $i<g$ give
$h^p(\cO_\Theta)=h^p(\cO_A)=\binom gp$ for $p\le g-2$; and for
$p=g-1$ the same sequence gives
$h^{g-1}(\cO_\Theta)=g+h^g(\cO_A(-\Theta))-1=g$, because
$h^g(\cO_A(-\Theta))=h^0(\cO_A(\Theta))=1$.
\end{proof}

\begin{proposition}\label{prop:additive}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety, with $\Theta$ symmetric, such that the difference graph with
$\nu=20$ of a general fibre of the Gauss map is isomorphic to
$\Gamma$. Label the sheets accordingly by morphisms
$x_\alpha\colon X\to A$, $\alpha\in R$. Then there are a point
$\varepsilon\in A$ with $2\varepsilon=0$ and a homomorphism $\varphi$
from the root lattice to the group of the morphisms $X\to A$ such that
\[
x_\alpha=\varepsilon+\varphi(\alpha)\qquad(\alpha\in R).
\]
Two pairs of adjacent roots have the same difference of sheets exactly
if they have the same difference of roots.
\end{proposition}

\begin{proof}
Put $D_\alpha=dx_\alpha$, a one-form on $X$ with values in $W$. As in \cite[Lemma~11.1]{GR}, the $D_\alpha$ are pairwise distinct: if
$D_\alpha=D_\beta$, then $x_\alpha-x_\beta$ is a constant $a$ with
$\Theta+a=\Theta$, so $a=0$.

\emph{Step 1.} Let $L$ be the Laplacian of $\Gamma$. For $\eta\in V$
the form $\sum_{\beta\sim\alpha}(x_\alpha-x_\beta)^*\eta$ is invariant
under the stabilizer of $\alpha$ in $\Pi$, which permutes the
neighbours of $\alpha$. By Lemma~\ref{lem:descentcubic} it is
$x_\alpha^*(B^t\eta)$ for an endomorphism $B$ of $W$, which does not
depend on $\alpha$ because $\Pi$ is transitive, and which preserves
every general hyperplane, so that it is a scalar $\lambda$. Hence
$LD=\lambda D$ for the vector $D=(D_\alpha)$, and $\lambda\ne0$
because $D$ is not constant. The eigenvalues of $L$ are $0$, $10$,
$18$, $22$, $24$, with the multiplicities $1$, $6$, $20$, $30$, $15$.
The eigenspace of $10$ consists of the functions
$\alpha\mapsto\ell(\alpha)$, $\ell$ a linear form on the root lattice.
The eigenspaces of $18$ and $24$ consist of even functions,
$u_{-\alpha}=u_\alpha$, and those of $10$ and $22$ of odd functions.

\emph{Step 2.} The eigenvalues $18$ and $24$ do not occur, since
$D_{-\alpha}=D_\alpha$ is excluded. Suppose $\lambda=22$. As in \cite{GR} let $\mathcal U$ be the space of the rational functions
$u$ on $R$ with $Lu=\lambda u$ and with equal differences along
oriented edges with equal differences of sheets. The group $\Pi$ acts
on it faithfully, and the count of \cite[Section~11]{GR} gives
\[
\lambda\dim\mathcal U\le\frac{72\cdot20}{20}=72,
\]
because the $72\cdot20$ oriented edges fall into classes of $20$. So
$\dim\mathcal U\le3$. But $\Pi$ is transitive on $72$ points, so it
has a subgroup of order nine. This subgroup has no element of order
nine, as a faithful rational representation of $\Z/9$ has dimension at
least six. So it is $(\Z/3)^2$, whose nontrivial irreducible rational
representations have dimension two and a kernel of order three, and a
faithful representation has dimension at least four. This is a
contradiction, and $\lambda=10$.

\emph{Step 3.} So $D_\alpha=\beta(\alpha)$ for a homomorphism $\beta$
from the root lattice to the one-forms on $X$ with values in $W$. If
$\alpha-\alpha'=\gamma$ is a root, the difference of the two sheets
has the differential $D_\gamma$, and these are different for different
$\gamma$. So a class of oriented edges with a fixed difference of
sheets lies in a class with a fixed difference of roots. Both have
$20$ elements, so they agree. This is the last assertion, and for a
root $\gamma$ we may put
\[
y_\gamma=x_\alpha-x_{\alpha-\gamma}\qquad\text{for any }\alpha
\text{ with }(\alpha,\gamma)=1 .
\]
Clearly $y_{-\gamma}=-y_\gamma$.

\emph{Step 4.} As $D_{-\alpha}=-D_\alpha$, the sum
$x_\alpha+x_{-\alpha}$ is a constant $c$. As $\Theta$ is symmetric,
$-x_\alpha$ is a sheet $x_{\alpha'}$, and $x_{-\alpha}-x_{\alpha'}=c$
gives $\alpha'=-\alpha$ and $c=0$. So $x_{-\alpha}=-x_\alpha$.

\emph{Step 5.} Let $(\alpha,\gamma)=1$ and $\beta=\alpha-\gamma$. Then
$x_\alpha=x_\beta+y_\gamma$. Also $(\gamma,-\beta)=1$ and
$\gamma-(-\beta)=\alpha$, so $x_\gamma+x_\beta=y_\alpha$ by Step~4.
With $t_\alpha=x_\alpha-y_\alpha$ the two equations give
$t_\alpha=-t_\gamma$ for adjacent roots. On three pairwise adjacent
roots this gives $2t_\alpha=0$, and then $t_\alpha=t_\gamma$ for
adjacent roots. As $\Gamma$ is connected, $t_\alpha$ is one point
$\varepsilon$ with $2\varepsilon=0$; it is constant on $X$ because a
morphism to the points of order two is. The second equation now reads
$y_{\beta+\gamma}=y_\beta+y_\gamma$ whenever $\beta$, $\gamma$ and
$\beta+\gamma$ are roots. An odd function on the roots with this
property is the restriction of a homomorphism $\varphi$ of the root
lattice, by induction on the height of a root.
\end{proof}

The relations of Steps 3 and 4 alone present the group
$\Z^6\oplus\Z/2$ on the generators $x_\alpha$; this agrees with the
statement.

\subsection{The summands and what remains}
For the weights $\lambda_1,\dots,\lambda_{27}$ the elements
$3\lambda_i$ lie in the root lattice. Put
\[
z_i=\varphi(3\lambda_i)\colon X\to A,\qquad M_i=\tfrac13\,dz_i .
\]
Then $z_i+z_j+z_k=0$ and $M_i+M_j+M_k=0$ for three weights with the
sum zero, and
\[
3\,(x_\alpha-\varepsilon)=z_i-z_j,\qquad D_\alpha=M_i-M_j
\]
for each of the six pairs with $\lambda_i-\lambda_j=\alpha$. As in \cite[Lemma~2.4]{GR} the $M_i$ are symmetric maps $H^*\to H$ at a general
point, $H$ being of dimension four when $g=5$, and every difference
$M_i-M_j$ for a pair with $\lambda_i-\lambda_j$ a root is invertible.
For the intermediate Jacobian of a cubic threefold $M_i$ has rank
two, its image being the plane of $H$ which belongs to the line
$\ell_i$.

\section{The triple point: the main theorem}\label{sec:triple}
In this section we prove the converse of
Proposition~\ref{prop:cubic}.

\begin{theorem}\label{thm:main}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension five. The following conditions are equivalent.
\begin{enumerate}
\item $(A,\Theta)$ is the intermediate Jacobian of a smooth cubic
threefold.
\item The difference graph with $\nu=20$ of a general fibre of the
Gauss map of $\Theta$ is the graph $\Gamma$ of the roots of $E_6$.
\end{enumerate}
In this case the monodromy group of the Gauss map is $W(E_6)$, acting
on the roots, and with the notation of
Proposition~\ref{prop:additive} the point $\varepsilon$ is the only
singular point of $\Theta$, of multiplicity three.
\end{theorem}

That (1) implies (2) is Proposition~\ref{prop:cubic}. For the converse
we may assume that $\Theta$ is symmetric, and by
Proposition~\ref{prop:additive} the points of a general Gauss fibre
are $x_\alpha=\varepsilon+\varphi(\alpha)$ with $2\varepsilon=0$ and a
homomorphism $\varphi$ of the root lattice. We show that this forces a
point of multiplicity three; the theorem of Casalaina-Martin
\cite[Corollary~2.2.4]{CM} then gives (1), the hyperelliptic Jacobians
being excluded by the degree $16$ of their Gauss map \cite[Section~10.2]{GR}, and the
remaining assertions hold for cubic threefolds by Proposition~\ref{prop:cubic}, the remark after its proof, and \cite{Be}.

The proof has three parts. First, effective divisors on $\Theta$ in
the class of $\Theta|_\Theta$ are reduced, so that two different
translates of $\Theta$ are never tangent along a divisor, and the
Gauss map contracts no divisor of the smooth locus. Secondly, the
additive form of the fibre propagates the property of passing through
a singular point along the graph $\Gamma$; this shows that
$\varepsilon$ is the only singular point and restricts the images of
the exceptional divisors over it. Thirdly, the degree $72$ of the
Gauss map, which is $48$ less than the degree for a smooth theta
divisor, cannot be accounted for by a double point.

Throughout $W=T_0A$, $U$ is the smooth locus of $\Theta$ and
$\gamma\colon U\to\PP(V)$ the Gauss map, with $V=W^*$. Podelski
\cite[Section~1.1]{Po} describes the degree of the Gauss map on the
locus of the principally polarized abelian varieties of dimension
five whose theta divisor has a singular locus of positive dimension;
by the tables given there the degree is at most $70$ or at least $76$
on this locus, so it is not $72$. So $\Theta$ has
isolated singular points. It has at least one, because the Gauss map
of a smooth theta divisor has degree $5!=120$ (see \cite{CGS}).

\subsection{Reduced divisors}
\begin{lemma}\label{lem:reduced} Let $(A,\Theta)$ be an indecomposable principally polarized abelian variety of dimension five whose theta divisor has isolated singular points. Every effective divisor on $\Theta$ which is numerically equivalent to
$\Theta|_\Theta$ is reduced. In particular the divisors of the
derivatives $\partial_v\theta|_\Theta$, $v\ne0$, are reduced, and so
is the divisor $(\Theta+a)|_\Theta$ for every $a\ne0$.
\end{lemma}

\begin{proof}
The divisor $\Theta$ is normal, an isolated hypersurface singularity of dimension four is factorial,
and the restriction $\operatorname{Pic}(A)\to\operatorname{Pic}(\Theta)$
is an isomorphism \cite[Exp.~XI and XII]{SGA2}. Suppose that
$2D\le F$ for a prime divisor $D$ and an effective divisor $F$
numerically equivalent to $\Theta|_\Theta$. Then
$\mathcal O_\Theta(D)$ is the restriction of a line bundle $L$ on
$A$. Let $\omega$ and $l$ be the first Chern classes of
$\mathcal O_A(\Theta)$ and of $L$. The cycles $D$ and $F-2D$ of $A$
are effective, with the classes $\omega l$ and $\omega(\omega-2l)$; here we use that a line bundle on $A$ whose restriction to $\Theta$ is numerically trivial is numerically trivial.
The class of an effective cycle of an abelian variety is represented
by an invariant form which is the average of its current of integration over the translations; for a cycle of codimension two this is a $(2,2)$-form, and it is nonnegative on every complex plane. Diagonalize
$l$ with respect to $\omega$, with the eigenvalues
$\lambda_1,\dots,\lambda_5$. On the coordinate planes of the indices
$i\ne j$ the two forms have the values $\lambda_i+\lambda_j$ and
$2-2(\lambda_i+\lambda_j)$, up to a positive factor. Hence
\[
0\le\lambda_i+\lambda_j\le1\qquad(i\ne j).
\]
The $\lambda_i$ are the eigenvalues of the endomorphism
$\phi_\Theta^{-1}\phi_L$ of $A$, which is symmetric for the Rosati
involution; its characteristic polynomial on the first homology group
is integral and has each $\lambda_i$ as a root twice. So the
$\lambda_i$ are algebraic integers, and a conjugate of
$\lambda_i+\lambda_j$ is again a sum $\lambda_{i'}+\lambda_{j'}$ with
$i'\ne j'$, because conjugate eigenvalues have the same multiplicity.
An algebraic integer all of whose conjugates lie in $[0,1]$ is $0$ or
$1$, since its norm is. With three different indices we get
$2\lambda_i\in\Z$, so $\lambda_i\in\Z$. If some $\lambda_i$ were
negative, all others would be at least one, and two of them would
have a sum greater than one. So the $\lambda_i$ are $0$ or $1$, and at
most one of them is $1$. If all vanish, $l$ is numerically trivial,
which is impossible for the class of the nonzero effective divisor
$D$. If exactly one is $1$, then $\phi_\Theta^{-1}\phi_L$ is a
symmetric idempotent different from $0$ and $1$, and the principal
polarization splits, against the assumption.
\end{proof}

\subsection{No contracted divisors}
\begin{lemma}\label{lem:nocontract}
\begin{enumerate}
\item The image under $\gamma$ of every prime divisor of $U$ has
dimension three.
\item For every irreducible hypersurface $B\subset\PP(V)$ the fibre of $\gamma$
over a general point of $B$ is not empty.
\item If $B$ is a hyperplane, then $\gamma$ is unramified at the
points of $U$ over a general point of $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) We follow \cite[Appendix~A]{GR}. Let $C\subset\Theta$ be a
complete curve on which $\gamma$ is defined and constant at the points
of $U$. If $C$ did not meet the singular locus, a derivative
$\partial_v\theta$ which does not vanish at one point of $C$ would
vanish nowhere on $C$ and would trivialize the ample line bundle
$\mathcal O(\Theta)$ on $C$. So $C$ meets the finite set of singular
points, and the fibres of $\gamma$ have dimension at most one, since a
complete surface contains complete curves avoiding a finite set.

Suppose that a prime divisor $D$ of $U$ has an image of dimension less
than three. Then the image is a surface $S$, and the fibres of
$D\to S$ are curves. Let $C_f$ be the closure of such a curve over
$[f]\in S$. It contains a singular point $p$ and lies in $p+T_f$,
where $T_f$ is the abelian subvariety generated by the differences of
its points. The tangent lines of $C_f$ lie in $\ker f$, so $f$
vanishes on the tangent space of $T_f$. There are countably many
abelian subvarieties $T$. For each of them the points $[f]$ with
$T_f=T$ lie in $\PP(\operatorname{Ann}T_0T)$, of dimension
$4-\dim T$. If $\dim T\le2$, the curves $C_f$ with $T_f=T$ lie in the
finitely many translates $p+T$, of dimension at most two. If
$\dim T\ge3$, they lie over a set of dimension at most one of $S$,
whose inverse image in $D$ has dimension at most two. So $D$ is
contained in a countable union of closed subsets of dimension at most
two, which is impossible.

(2) Let $G$ be an equation of $B$, of degree $d$. Substituting the
derivatives of $\theta$ gives a section of $\mathcal O(d\Theta)$ on
$\Theta$, which is not zero because $\gamma$ is dominant. Its divisor
is not empty and not contained in the singular locus. By (1) each of
its components which meets $U$ maps onto $B$.

(3) For a hyperplane the section is $\partial_v\theta$, and its
divisor is reduced by Lemma~\ref{lem:reduced}. At a general point of
a component the pullback of the equation of $B$ vanishes to the first
order, and the restriction of $\gamma$ to the component is unramified
onto $B$ by (1). So $\gamma$ is a local isomorphism there.
\end{proof}

\subsection{Propagation along the graph}
Let $\widehat\Theta$ be the normalization of the closure of the graph
of $\gamma$ in $\Theta\times\PP(V)$, with its maps to $\Theta$ and to
$\PP(V)$. Near a singular point $p$ of $\Theta$ the closure of the
graph is the blow-up of the ideal $J$ generated by the derivatives of
a local equation, which is primary to the maximal ideal. Its fibre
over $p$ is a divisor, embedded in $\{p\}\times\PP(V)$; so the
components of the exceptional divisor of $\widehat\Theta$ over $p$ map
finitely onto hypersurfaces of $\PP(V)$. Let $B$ be one of them.

The map $\widehat\Theta\to\PP(V)$ is finite over a neighbourhood of
the general point of $B$. We may take for $X$ the normalization of
$\widehat\Theta$ in the Galois closure; then the sheets are morphisms
$x_\alpha\colon X\to\widehat\Theta$ over such a neighbourhood, the
identities of Proposition~\ref{prop:additive} hold for their
compositions with the map to $A$, and for a prime divisor $\Delta$
of $X$ over $B$ every point of $\widehat\Theta$ over a general point
of $B$ is the value of some sheet at a point of $\Delta$. We say that
a sheet \emph{specializes to} a point $p$ of $A$ on $\Delta$ if its
composition with the map to $A$ is constant equal to $p$ on $\Delta$.
A sheet which is not constant on $\Delta$ takes its general value in
$U$, because the singular locus is finite, and then its image in
$\Theta$ is a divisor, because it maps onto $B$ under $\gamma$.

\begin{lemma}\label{lem:onlyeps}
The only singular point of $\Theta$ is $\varepsilon$, and no
component of the exceptional divisor of $\widehat\Theta$ maps onto a
hyperplane.
\end{lemma}

\begin{proof}
Let $p$ be a singular point, $B$ the image of a component of the
exceptional divisor over $p$, and $\Delta$ a prime divisor of $X$ over
$B$ on which a sheet $x_\alpha$ specializes to $p$.

Suppose that $p\ne\varepsilon$, and put $a=p-\varepsilon$. For a
neighbour $\beta$ of $\alpha$ the vector $\beta-\alpha$ is a root, and
on $\Delta$
\[
x_{\beta-\alpha}=x_\beta-x_\alpha+\varepsilon=x_\beta-a .
\]
If $x_\beta$ is not constant on $\Delta$, its image is a divisor $D$
of $\Theta$, and $x_{\beta-\alpha}$ is not constant either. At a
general point $u=x_\beta(\xi)$ of $D$ both $u$ and $u-a$ are smooth
points of $\Theta$ with the same image under the Gauss map. So
$\Theta$ and $\Theta+a$ are tangent to each other along $D$, and the
divisor $(\Theta+a)|_\Theta$ contains $2D$, which contradicts
Lemma~\ref{lem:reduced}. Hence all twenty neighbours of $\alpha$
specialize to points on $\Delta$. A root and its neighbours span the
root lattice over the rational numbers, so a multiple of
$\varphi(\gamma)$ is constant on $\Delta$ for every root $\gamma$,
and then $\varphi(\gamma)$ itself is constant. So all sheets are
constant on $\Delta$. Their values are singular points, since a sheet
with a smooth value on $\Delta$ varies with the point of $B$. This
contradicts Lemma~\ref{lem:nocontract}(2). So $p=\varepsilon$.

Suppose now that $B$ is a hyperplane. The set of the roots whose
sheets specialize to $\varepsilon$ on $\Delta$ is not empty, and by
Lemma~\ref{lem:nocontract}(2) it is not the set of all roots. As
$\Gamma$ is connected, there are adjacent roots $\alpha,\beta$ such
that $x_\alpha$ specializes to $\varepsilon$ and $x_\beta$ does not.
Then $x_{\beta-\alpha}=x_\beta$ on $\Delta$: two different sheets
have the same values on $\Delta$, at smooth points of $\Theta$ over
the general point of $B$. Then $\gamma$ is ramified at these points,
against Lemma~\ref{lem:nocontract}(3).
\end{proof}

\subsection{The degree lost at the singular point}
Let $F$ be a local equation of $\Theta$ at $\varepsilon$ and $J$ the
ideal of its derivatives on $\Theta$. On $\widehat\Theta$ we have
$J\mathcal O=\mathcal O(-E)$ for an effective divisor $E$ over
$\varepsilon$, and $h+E$ is the pullback of $\Theta|_\Theta$, where
$h$ is the pullback of the hyperplane class. Since $\theta^4=120$,
$h^4=72$, and the pullback of $\Theta|_\Theta$ is trivial on $E$,
\begin{equation}\label{eq:fortyeight}
48=(h+E)^4-h^4=E\cdot h^3=\sum_Da_D\,[\C(D):\C(B_D)]\,\deg B_D ,
\end{equation}
where $D$ runs through the components of $E$, $a_D$ is the order of
$J$ along $D$, and $B_D\subset\PP(V)$ is the image of $D$. The number
$E\cdot h^3$ is the multiplicity of the ideal $J$ on the
hypersurface, and by Teissier \cite{Te1}
\begin{equation}\label{eq:teissier}
48=\mu^{(5)}+\mu^{(4)},
\end{equation}
where $\mu^{(i)}$ is the Milnor number of the restriction of $F$ to a
general linear subspace of dimension $i$ through the point. The
numbers in \eqref{eq:fortyeight} and the hypersurfaces $B_D$, up to a
linear change of coordinates, do not depend on the choice of local
coordinates and of the equation.

\begin{proposition}\label{prop:nodouble}
The multiplicity of $\Theta$ at $\varepsilon$ is at least three.
\end{proposition}

\begin{proof}
Suppose that $\varepsilon$ is a double point. The theta function is
even or odd at the point $\varepsilon$ of order two, so here it is
even, and after averaging the equation $F$ is even. Let $5-k$ be the
rank of its quadratic part. By the splitting lemma with parameters, in
which the critical section is an odd function, there are coordinates
$y\in\C^{5-k}$, $x\in\C^k$ with
\[
F=\tfrac12\sum_iy_i^2+u(x),
\]
where $u$ is even, of order $d\ge4$ when $k>0$, with an isolated
critical point. Let $P$ be the term of degree $d$ of $u$. The ideal
$J$, the divisor $E$ and the numbers $a_D$ do not depend on the
coordinates. In the new coordinates the Gauss map is the composition
of the map $[y:du(x)]$ with the transpose of the inverse of the
differential of the change of coordinates, which tends to a fixed
invertible linear map at the origin; so the hypersurfaces $B_D$ are
the images under this linear map of the sets of the limits of
$[y:du(x)]$, and in the rest of the proof we may work with the map
$[y:du(x)]$.

If $k=0$, the point is an ordinary double point and the number in
\eqref{eq:teissier} is $2$. If $k\ge4$, or if $k=3$ and $d\ge6$, then
$\mu^{(5)}=\mu(u)\ge(d-1)^k>48$.

Let $k=1$. On the hypersurface $|y|^2$ is at least of the order of $|x|^d$, and
$du$ of the order of $|x|^{d-1}$, which is smaller. So all limits of
$[y:du(x)]$ have the last coordinate zero, and $B_D$ is a hyperplane,
against Lemma~\ref{lem:onlyeps}.

Let $k\ge2$. The limits with $du$-part zero form a space of dimension
$4-k<3$, so at a general point of a component $D$ the last block $b$
of the limit $[y:b]$ is not zero. Consider an analytic arc on the hypersurface tending to the origin with
this limit, with parameter $\sigma$, and write
\[
x(\sigma)=\sigma^m(v_0+O(\sigma)),\qquad
du(x(\sigma))=\sigma^L(b+O(\sigma)),\qquad v_0\ne0 .
\]
Then $L\ge(d-1)m$, and $y(\sigma)=O(\sigma^L)$ because the limit of
$[y:du(x)]$ has the nonzero last block $b$. We claim that
\begin{equation}\label{eq:arc}
y=O(|x|^{d-1}),\qquad P(v_0)=0,\qquad b(v_0)=0 .
\end{equation}
The first assertion has just been shown. The equation of the
hypersurface gives $u(x(\sigma))=O(\sigma^{2L})$, while
$u(x(\sigma))=\sigma^{dm}(P(v_0)+O(\sigma))$; as
$2L\ge2(d-1)m>dm$, we get $P(v_0)=0$. Differentiating the equation
along the arc gives $du(x)(x')=-y\cdot y'$. The left side is
$m\,b(v_0)\,\sigma^{L+m-1}+\dots$, and the right side is
$O(\sigma^{2L-1})$; as $L>m$, we get $b(v_0)=0$. The point $[v_0]$ is a function of the general point of $D$: the
blow-up of $\varepsilon$ with the weights $d-1$ on $y$ and $1$ on $x$
is proper over $\Theta$, so the rational map from the normal variety
$\widehat\Theta$ to it is defined at the general point $q$ of $D$; the
limit of every arc through $q$ is the image of $q$, and by
\eqref{eq:arc} it lies in the chart $x=tv$, $y=t^{d-1}Y$, where it is
the point $(v_0,Y_0)$. If it is constant, then $B_D$ lies in the hyperplane
$b(v_0)=0$, against Lemma~\ref{lem:onlyeps}. For $k=2$ the binary form
$P$ has finitely many zeros, so this excludes $k=2$.

It remains that $k=3$ and $d=4$, so that $P$ is a ternary quartic.
The restriction of $F$ to a general subspace of dimension three or
four is again a sum of two squares and an even function, in one or
two variables, whose quartic term is the restriction of $P$ to a
general line or plane through the origin. So $\mu^{(3)}=3$. Suppose
that $P$ has a multiple factor. Then its restriction to a general
plane is a binary quartic with a multiple root, and the even function
of two variables with this quartic term has a Milnor number at least $11$: the Milnor number is $9$ exactly if the quartic term has no multiple root, so here it is at least $10$; and the Milnor number of an even function is odd, because a general even deformation has a nondegenerate critical point at the origin and its other critical points in pairs $\pm x$. So
$\mu^{(4)}\ge11$. The sectional Milnor numbers satisfy
$\mu^{(3)}\mu^{(5)}\ge(\mu^{(4)})^2$ \cite{Te2}, so
$\mu^{(5)}\ge41$, and $\mu^{(5)}+\mu^{(4)}\ge52$, against
\eqref{eq:teissier}. So $P$ is reduced.

By \eqref{eq:arc} and the argument for $k=2$, for every component $D$
the point $[v_0]$ runs through a dense subset of an irreducible
component $C$ of the plane quartic curve $P=0$. Consider the chart
$x=tv$, $y=t^3Y$, with one coordinate of $v$ equal to one. In it the
equation of the hypersurface, divided by $t^4$, and the Gauss map are
\[
P(v)+O(t^2)+\tfrac12t^2\sum_iY_i^2=0,\qquad[\,Y:dP(v)+O(t^2)\,].
\]
At a general point of $C$ the differential $dP$ does not vanish, so
the chart is smooth along the divisor $t=0$ over $C$ at its general
points, the ideal $J$ has the order three along this divisor, and the
Gauss map is defined there. By \eqref{eq:arc} and the properness of the weighted blow-up, the valuation of $D$ has a centre on this divisor. The centre is the whole divisor, because the image of $D$ under the Gauss map has dimension three. At a general point of the divisor the weighted blow-up is smooth, so its local ring along the divisor is a discrete valuation ring, and a valuation centred on the whole divisor is the valuation of the divisor. So $D$ is this divisor: the component $D$ determines the component $C$, different components $D$ belong to different components $C$, the order of $J$ along $D$ is $a_D=3$, and $B_D$ is the set of the points
$[Y:b]$ with $[b]$ in the dual curve $C^\vee$. If $C$ is a line, this
set has dimension two, which is impossible. Otherwise $D\to B_D$ is
birational, since $C\to C^\vee$ is, and
$\deg B_D=\deg C^\vee\le\deg C(\deg C-1)$. Now
\eqref{eq:fortyeight} gives
\[
48\le3\sum_C\deg C\,(\deg C-1)\le3\cdot4\cdot3=36 ,
\]
the sum over the components of the quartic. This contradiction shows
that $\varepsilon$ is not a double point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:onlyeps} and Proposition~\ref{prop:nodouble} the
theta divisor has a point of multiplicity at least three. By
\cite[Theorem~3 and Corollary~2.2.4]{CM} the multiplicity is three and
$(A,\Theta)$ is the intermediate Jacobian of a smooth cubic threefold
or a hyperelliptic Jacobian, and the second is excluded by the degree
of the Gauss map.
\end{proof}

\begin{remark}
The proof uses the dimension five in three places: in the result of Podelski, which is available as a preprint, in the factoriality of $\Theta$, and in the theorem of Casalaina-Martin. Lemma~\ref{lem:reduced} holds for every
indecomposable principally polarized abelian variety of dimension at
least five whose theta divisor has isolated singular points, with the
same proof, and shows that for such a theta divisor two different
translates are never tangent along a divisor.
\end{remark}

\section{From surfaces to the cubic threefold}\label{sec:surfaces}
The proof of Theorem~\ref{thm:main} does not use the summands $z_i$.
In this section and the next we describe a second route from the
additive form of the fibre to the cubic threefold, through the
summands. It leads directly to the Fano surface, and it uses neither
the classification of the degrees of the Gauss map in dimension five
nor the local analysis of Section~\ref{sec:triple}; but it needs a
hypothesis on the monodromy, which by Theorem~\ref{thm:main} is always
satisfied. The route reduces to one statement about the rank of the
maps $M_i$.

\begin{proposition}\label{prop:ranktwo}
Let $(A,\Theta)$ be as in Proposition~\ref{prop:additive}, of
dimension five, and suppose that $M_i$ has rank two at a general point
of $X$ for one $i$. Then $(A,\Theta)$ is the intermediate Jacobian of
a smooth cubic threefold.
\end{proposition}

The proof shows that $\Theta$ has a point of multiplicity at least
three, and then uses a theorem of Casalaina-Martin \cite[Corollary~2.2.4]{CM}: an indecomposable principally
polarized abelian variety of dimension five whose theta divisor has a
triple point is the intermediate Jacobian of a smooth cubic threefold
or the Jacobian of a hyperelliptic curve. By \cite[Theorem~3]{CM} the multiplicity of a point of such a theta divisor is at most
three.

We say that two weights are \emph{skew} if their difference is a root
and that they \emph{meet} otherwise; the weights which meet a given
one are the ten weights which occur with it in a triple with the sum
zero. We use the following facts about the $27$ weights: at most six
are pairwise skew and at most three meet pairwise; a weight outside a
triple with the sum zero meets exactly one weight of the triple; for
two weights $k,l$ which meet there is a weight which is skew to $k$
and meets $l$; the graph of the skew pairs is connected.

\begin{proof}
\emph{Step 1: the monodromy acts through $W(E_6)\times\{\pm1\}$.} Let
$\sigma\in\Pi$, acting on the labels by a permutation of the roots.
From $x_{-\alpha}=-x_\alpha$ we get $\sigma(-\alpha)=-\sigma(\alpha)$.
If $\alpha=\beta+\gamma$ are roots, then
$x_\alpha-x_\beta=x_\gamma-\varepsilon$; composing with $\sigma$, which preserves the difference graph, the root $\sigma\alpha-\sigma\beta$ has the same differential as
$\sigma\gamma$ and so is equal to it. Hence $\sigma$ is induced by an
automorphism of the root lattice which preserves the roots, that is,
by $\pm w$ with $w\in W(E_6)$, and
$z_i\circ\sigma=\pm z_{w(i)}$. Let $G\subset W(E_6)$ be the group of
these $w$, and $G_+$ the subgroup of those which come with the sign
$+$; the elements with the sign $+$ form a
subgroup of index at most two in $\Pi$.

\emph{Step 2: $G$ is transitive on the $27$ weights.} The group $G$ is
transitive on the $36$ pairs $\pm\alpha$. Each pair $\pm\alpha$ is the
difference of six unordered skew pairs of weights. Let $O$ be an orbit
of $G$ on the weights, and let $t$ and $u$ be the numbers of the six
pairs which lie in $O$ and which have one element in $O$; they do not
depend on $\alpha$. Counting the skew pairs with an element in $O$
gives $16\,|O|=36\,(2t+u)$, so $|O|$ is divisible by nine. If
$|O|=9$, the number $36t$ of skew pairs in $O$ is $0$ or $36$, and
$O$ would consist of nine weights which meet pairwise or of nine
which are pairwise skew, since $36t\le\binom92$. So no orbit has nine
elements, and $|O|=27$.

\emph{Step 3: there are $w\in G_+$ and $i$ with $w(i)$ skew to $i$.}
Otherwise every orbit of $G_+$ on the weights consists of weights
which meet pairwise and has at most three elements, and the orbit of
a root $\lambda_a-\lambda_b$ under $G_+$ has at most nine elements,
whereas it has at least $36$.

\emph{Step 4: the surfaces.} The weight lattice contains the root
lattice with index three. The quotient is generated by the class of one weight $\lambda_0$. On a connected finite \'etale cover $X'\to X$ there is a morphism $s\colon X'\to A$ with $3s=\varphi(3\lambda_0)$, and $\psi(\alpha+n\lambda_0)=\varphi(\alpha)+ns$, for $\alpha$ in the root lattice and $n\in\Z$, is a well-defined homomorphism from the weight lattice which extends $\varphi$. With $s_i=\psi(\lambda_i)$ we have $3s_i=z_i$ and
\[
x_\alpha=\varepsilon+s_i-s_j\quad\text{whenever }
\lambda_i-\lambda_j=\alpha ,\qquad ds_i=M_i .
\]
We may assume that $X'$ is Galois over $\PP(V)$. By Steps 1 and 2 all
$M_i$ have rank two, and the closures $S_i$ of the images of the
$s_i$ are irreducible surfaces with $S_{w(i)}=\pm S_i+\tau$ for the
elements of the Galois group, with points $\tau$ of order three. For
skew $i,j$ the set $S_i-S_j$ is closed and irreducible of dimension at
most four and contains $\Theta-\varepsilon$, so
$\Theta=\varepsilon+S_i-S_j$. With $i$ and $j=w(i)$ as in Step~3 we
get, for $S=S_i$ and a point $c$,
\[
\Theta=c+S-S .
\]

\emph{Step 5: the tangent cone at $c$.} For a smooth point $p$ of $S$
and a curve in $S$ through $p$, the translate of the curve by $c-p$
lies in $\Theta$ and passes through $c$. So the tangent cone of
$\Theta$ at $c$, a hypersurface of degree $\operatorname{mult}_c\Theta$
in $\PP(W)=\PP^4$, contains the closure $Y$ of the union of the lines
$\PP(T_pS)$, which is irreducible. At a general point of $X'$ over a
general hyperplane $H$ the plane $P_k=\operatorname{im}M_k\subset H$ is
the tangent plane of $S_k$ at $s_k$, and by Step~2 it is a tangent
plane of $S$. So $Y\cap\PP(H)$ contains the $27$ lines $\PP(P_k)$.
They have two properties. If $k,l$ are skew, $M_k-M_l$ is invertible,
so $P_k+P_l=H$ and the two lines are disjoint. If $k,l$ meet, then
$M_k+M_l=-M_m$ has rank two; if $P_k\cap P_l=0$, the symmetric map
$M_k+M_l$ maps the annihilator of $P_l$ onto $P_k$ and that of $P_k$
onto $P_l$ and has rank four; so the two lines meet or coincide.

Suppose that $Y$ lies in a hyperplane $H_0$. Then two disjoint lines
would lie in the plane $H_0\cap\PP(H)$. Suppose that $Y$ lies in an
irreducible quadric $Q$. For general $H$ the surface $Q\cap\PP(H)$ is
a quadric cone or a smooth quadric. On a cone any two lines meet. On a
smooth quadric disjoint lines belong to the same ruling; as the graph
of the skew pairs is connected, all $27$ lines belong to one ruling,
and two of them which meet coincide. Take $k,l$ which meet and $d$
skew to $k$ and meeting $l$: then $P_k=P_l$, and $P_d$ is disjoint
from $P_k$ and meets $P_l$, a contradiction. Hence the tangent cone
has degree at least three.

\emph{Step 6.} By the theorem quoted above $(A,\Theta)$ is the
intermediate Jacobian of a smooth cubic threefold or a hyperelliptic
Jacobian. The Gauss map of a hyperelliptic Jacobian of dimension five
has degree $16$, not $72$.
\end{proof}

So this route is reduced to the statement that the
summands $M_i$ have rank two. Their rank is at least two, because
$M_i-M_j$ is invertible for skew $i,j$, and it is the dimension of
the image of $z_i$; the cases to exclude are that these images are
threefolds or divisors. This is done in the next section under a
hypothesis on the monodromy. Before that we record two general
facts.

\begin{lemma}\label{lem:gauss27}
Let $Z$ be the image of $z_1$. Every $z_k$ has the image $Z$ or $-Z$,
and the points of the conormal variety of $Z$ over a general
hyperplane are among the points $\pm z_k$. In particular its degree
over $\PP(V)$ is at most $54$, and at most $27$ if $Z\ne-Z$.
\end{lemma}

\begin{proof}
By Steps 1 and 2 of the proof of Proposition~\ref{prop:ranktwo}, which
do not use the rank, for every $k$ there is $\sigma\in\Pi$ with
$z_1\circ\sigma=\pm z_k$, and every $z_1\circ\sigma$ is of this form.
The map from $X$ to the conormal variety of $Z$ given by $z_1$ and the
projection to $\PP(V)$ is dominant, so the points of the conormal
variety over a general hyperplane are the points $z_1\circ\sigma$.
\end{proof}

So the question is whether a subvariety of $A$ whose conormal variety
has degree at most $54$ over $\PP(V)$, with the monodromy and the
additive relations above, can have dimension three or four.

In \cite{GR} the corresponding statement, rank one for the
summands of a Jacobian, is obtained from exterior identities which
come from the descent of two-forms and three-forms and which hold at
every point. Here this method gives much less. Let $(\ ,\ )$ be the
invariant form on the weights and $e_1,\dots,e_6$ an orthonormal
basis, and put $T=\sum_a\Lambda^2M(e_a)$, where $M$ is the linear
extension of $\lambda_i\mapsto M_i$. For every linear $M$ and every
root $\alpha$
\[
\sum_{(\lambda_i,\alpha)=\pm1}\Lambda^2M_i=2\,\Lambda^2D_\alpha+2\,T,
\qquad\sum_{i=1}^{27}\Lambda^2M_i=6\,T,\qquad
\sum_{\alpha}\Lambda^2D_\alpha=24\,T .
\]
So all the identities for two-forms, those attached to one root
included, are equivalent to the single identity $T=0$, which is the
identity $\sum_\alpha\Lambda^2D_\alpha=0$ for the sheets of $\Theta$
itself. The identities for three-forms give nothing if the stabilizer of a
root in $\Pi$ contains an element with the sign $-$. The identity
$T=0$ has solutions in which all $M_i$ are invertible: for general
pairwise orthogonal linear forms $\ell_1,\dots,\ell_4$ on the weights,
$M(\lambda)=\operatorname{diag}(\ell_1(\lambda),\dots,\ell_4(\lambda))$
is one. So, unlike for the Johnson graph, the rank cannot be found
from the identities for two-forms at one point. What has not been
used is that the $M_i$ are the second derivatives of functions: in an
affine chart of $\PP(V)$ one has $M_i=\operatorname{Hess}h_i$ with
$h_i$ additive in the weight, and $T=0$ says that
$\bigl(\partial_i\partial_kh,\partial_j\partial_lh\bigr)$ is
symmetric in all four indices. For example, this excludes that all
$M_i$ are multiples of one invertible map: if
$\operatorname{Hess}a=\rho\operatorname{Hess}b$ with
$\operatorname{Hess}b$ of rank at least two, then $\rho$ is constant.
When the signs are $+$, the three-forms attached to one root do give
an identity, and it decides the rank; this is the content of the next
section.

\section{The rank when the monodromy lies in $W(E_6)$}\label{sec:rankW}
By Step~1 of the proof of Proposition~\ref{prop:ranktwo} every element
of $\Pi$ acts on the root lattice by $w$ or by $-w$ with
$w\in W(E_6)$; as $-1$ does not lie in $W(E_6)$, the sign is well
defined. For the cubic threefold the monodromy is $W(E_6)$ itself,
and all signs are $+$.

\begin{theorem}\label{thm:plus}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension five, with $\Theta$ symmetric, such that the
difference graph with $\nu=20$ of a general fibre of the Gauss map is
the graph of the roots of $E_6$. Let $\Pi_+$ be the subgroup of the
elements of the monodromy group $\Pi$ which act on the root lattice
with the sign $+$. Suppose that $\Pi_+=\Pi$, or that $\Pi_+$ is not
transitive on the $72$ roots. Then $(A,\Theta)$ is the intermediate
Jacobian of a smooth cubic threefold.
\end{theorem}

By Proposition~\ref{prop:ranktwo} it suffices to show that the maps
$M_i$ have rank two. This follows from the next two lemmas. For a
root $\alpha$ call the twelve weights with $(\lambda_i,\alpha)=\pm1$
the double six of $\alpha$. For a symmetric map
$M\colon H^*\to H$ the third exterior power $\Lambda^3M$ is, after
the choice of a volume form on $H$, the adjugate
$\operatorname{adj}M\colon H\to H^*$, a symmetric map with
$M\operatorname{adj}M=\det M$.

\begin{lemma}\label{lem:cubicidentity}
Under the hypothesis of Theorem~\ref{thm:plus}, at a general point of
$X$ and for every root $\alpha$,
\[
\sum_{(\lambda_i,\alpha)=\pm1}\operatorname{adj}M_i=0 .
\]
\end{lemma}

\begin{proof}
Suppose first that $\Pi_+=\Pi$. For a constant three-form
$\phi\in\Lambda^3V$ on $A$ put
$K_\alpha(\phi)=\sum z_i^*\phi$, the sum over the double six of
$\alpha$. An element of $\Pi$ which fixes $\alpha$ acts by some
$w\in W(E_6)$ with $w\alpha=\alpha$, so that
$z_i\circ\sigma=z_{w(i)}$ and $w$ permutes the double six. Hence
$K_\alpha(\phi)$ is invariant under the stabilizer of $\alpha$, and by
Lemma~\ref{lem:descentcubic} $K_\alpha(\phi)=x_\alpha^*\Phi_\alpha(\phi)$ for a unique $\Phi_\alpha(\phi)\in\Lambda^3V$; for three-forms the lemma applies because $\Theta$ is normal with rational singularities \cite{EL}, so that the holomorphic three-forms on a resolution of $\Theta$ are the restrictions of those of $A$. Composing with elements of $\Pi$,
which is transitive on the roots and acts with the sign $+$, gives
$\Phi_{w\alpha}=\Phi_\alpha$ for all $w$ which occur; so
$\Phi_\alpha=\Phi$ does not depend on $\alpha$. The roots $\alpha$
and $-\alpha$ have the same double six, so
$K_{-\alpha}=K_\alpha$. But $x_{-\alpha}=-x_\alpha$, and $-1$ acts on
$\Lambda^3V$ by $-1$, so
$x_{-\alpha}^*\Phi(\phi)=-x_\alpha^*\Phi(\phi)$. Hence
$x_\alpha^*\Phi(\phi)=0$. As $D_\alpha$ maps the tangent space onto a
general hyperplane and a three-form which vanishes on every
hyperplane is zero, $\Phi=0$. At a general point
$z_i^*\phi=27\,\phi\circ\Lambda^3M_i$, which gives the assertion.

Now let $\Pi_+\ne\Pi$ be not transitive on the roots. It has index
two, so it has two orbits $O$ and $O'$ of $36$ roots, and the
stabilizer of a root in $\Pi$ has the same order as its stabilizer in
$\Pi_+$ and lies in $\Pi_+$. So $K_\alpha(\phi)$ is again invariant
under the stabilizer, $K_\alpha(\phi)=x_\alpha^*\Phi_\alpha(\phi)$,
and $\Phi_\alpha$ is constant on $O$ and on $O'$. If $-O=O$, the
argument above gives $\Phi_\alpha=0$ on both orbits. The other case,
$O'=-O$, does not occur. Indeed, the elements $w\in W(E_6)$ by which
$\Pi$ acts would all preserve $O$: those of $\Pi_+$ do, and an
element which acts by $-w$ exchanges $O$ and $O'=-O$. The group of
these $w$ is transitive on the $36$ pairs $\pm\alpha$, so its order
is even and it contains an involution. Let $w$ be an involution in this group. The elements
of $W(E_6)$ which fix the eigenspace of $w$ for the eigenvalue $1$
pointwise form a group generated by reflections
\cite[Theorem~1.12]{Hum}; it contains $w\ne1$, so there is a root
$\beta_1$ orthogonal to this eigenspace, and $w\beta_1=-\beta_1$,
whereas $O$ contains exactly one of the two.
\end{proof}

\begin{lemma}\label{lem:noclifford}
Let $H$ be a vector space of dimension four and
$M\colon\lambda\mapsto M(\lambda)$ a linear map from the weight
lattice of $E_6$ to the symmetric maps $H^*\to H$ such that
$M(\alpha)$ is invertible for every root $\alpha$,
$M(\lambda_i)\ne0$ for every weight, and
$\sum_{(\lambda_i,\alpha)=\pm1}\operatorname{adj}M(\lambda_i)=0$ for
every root $\alpha$. Suppose that the ranks of the $27$ maps
$M(\lambda_i)$ are equal. Then they are at most two.
\end{lemma}

\begin{proof}
We extend $M$ linearly to the complex vector space $\mathfrak h$
spanned by the weights.

\emph{Step 1.} The matrix with $36$ rows and $27$ columns which
records the weights in the double sixes has rank $21$, and its kernel
consists of the functions $i\mapsto\ell(\lambda_i)$ with $\ell$
linear. So there is a linear map $C$ from $\mathfrak h$ to the
symmetric maps $H\to H^*$ with
$\operatorname{adj}M(\lambda_i)=C(\lambda_i)$ for all $i$. If $C=0$
we are done; suppose $C\ne0$. Then $C(\lambda_i)\ne0$ for all $i$,
because the ranks are equal.

\emph{Step 2.} The endomorphism $M(\lambda)C(\lambda)$ of $H$ is
quadratic in $\lambda$ and is the scalar $\det M(\lambda_i)$ at the
weights. The $27$ tensors $\lambda_i\otimes\lambda_i$ span the
symmetric square of $\mathfrak h$, so the part without trace vanishes
identically:
\[
M(\lambda)\,C(\lambda)=q(\lambda)
\]
with a quadratic form $q$. If $q=0$, then $C(\alpha)=0$ for all
roots, and $C=0$. So $q\ne0$, and where $M(\lambda)$ is invertible
$C(\lambda)=q(\lambda)M(\lambda)^{-1}$, hence
\[
q(\lambda)\operatorname{adj}M(\lambda)=\det M(\lambda)\,C(\lambda)
\]
as polynomials.

\emph{Step 3: the entries of $C$ have a common factor.} Then
$C=\ell\,C_0$ with a linear form $\ell$ and a constant $C_0$, and
$M(\lambda)C_0=\ell'(\lambda)$ with a linear form $\ell'\ne0$. So
$C_0$ is invertible and $M(\lambda)=\ell'(\lambda)C_0^{-1}$. Then
$\operatorname{adj}M(\lambda_i)=C(\lambda_i)$ reads
$\ell'(\lambda_i)^3=\det(C_0)\,\ell(\lambda_i)$. For a triple of
weights with the sum zero the values $a,b,c$ of $\ell'$ satisfy
$a+b+c=0$ and $a^3+b^3+c^3=0$, so $3abc=0$, and one of the three maps
$M(\lambda_i)$ vanishes, which is excluded.

\emph{Step 4: the entries of $C$ have no common factor.} Then the
last identity of Step~2 shows that $q$ divides $\det M$, because an
irreducible factor of $q$ which, with its multiplicity, does not
divide $\det M$ would divide all entries of $C$:
$\det M=q\,q'$ and $\operatorname{adj}M=q'\,C$. At the weights
$q'(\lambda_i)=1$, so $q'(\lambda)=\frac34(\lambda,\lambda)$. For
$(\lambda,\lambda)=0$ we get $\operatorname{adj}M(\lambda)=0$, so
$M(\lambda)$ is not invertible, and $q(\lambda)=0$. The form
$(\lambda,\lambda)$ is irreducible, so $q=c\,(\lambda,\lambda)$ with
$c\ne0$. Put $M'=C/c$, so that
$M(\lambda)M'(\lambda)=(\lambda,\lambda)$. Choose $\lambda_0$ with
$(\lambda_0,\lambda_0)=1$, put $e=M(\lambda_0)$, which is invertible
with $M'(\lambda_0)=e^{-1}$, and $N(\lambda)=M(\lambda)e^{-1}$. The
polarized identity with $\lambda_0$ gives
$eM'(\lambda)=2(\lambda,\lambda_0)-N(\lambda)$, and therefore
\[
N(\lambda)^2=-(\lambda,\lambda)\qquad\text{for }(\lambda,\lambda_0)=0 .
\]
So the endomorphisms $\sqrt{-1}\,N(\lambda)$, for $\lambda$ in the
orthogonal complement of $\lambda_0$, make $H$ a module over the
Clifford algebra of a nondegenerate quadratic form in five
variables. As $M(\lambda)=N(\lambda)e$ and $e$ are symmetric, every
$N(\lambda)$ is self-adjoint for the symmetric bilinear form $e^{-1}$
on $H$. But $H$ is an irreducible module, of dimension four, and the
bilinear forms on it for which the five generators are self-adjoint
form a space of dimension one, spanned by a skew form: in the model
$\gamma_1=\sigma_1\otimes1$, $\gamma_2=\sigma_2\otimes1$,
$\gamma_3=\sigma_3\otimes\sigma_1$,
$\gamma_4=\sigma_3\otimes\sigma_2$,
$\gamma_5=\sigma_3\otimes\sigma_3$ with the Pauli matrices, it is the
form with the matrix $\gamma_2\gamma_4$. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plus}]
The maps $M_i$ depend linearly on the weight, the $M(\alpha)=D_\alpha$
are invertible, the $M_i$ have the same rank by Steps~1 and~2 of the
proof of Proposition~\ref{prop:ranktwo}, and this rank is at least
two. By Lemmas~\ref{lem:cubicidentity} and~\ref{lem:noclifford} it is
two, and Proposition~\ref{prop:ranktwo} applies.
\end{proof}

\begin{remark}
The hypothesis on $\Pi_+$ is used only in
Lemma~\ref{lem:cubicidentity}: if the stabilizer of a root contained
elements with the sign $-$, the form $K_\alpha(\phi)$ would change
sign under them, and the descent would give no identity. By
Theorem~\ref{thm:main} the monodromy is $W(E_6)$ and all signs are
$+$, so the hypothesis holds, and the maps $M_i$ have rank two for
every theta divisor with the difference graph $\Gamma$.
\end{remark}

\section{The degree of the Gauss map and ordinary singular points}\label{sec:open}
For theta divisors with the simplest singular points the degree $72$
alone leaves two possibilities, and the ramification of the Gauss map
can be counted. This gives a second view of the role of the triple
point in Theorem~\ref{thm:main}.

Call an
isolated singular point \emph{ordinary} if its projectivized tangent
cone is a smooth hypersurface of $\PP^4$; its degree is the
multiplicity $m$ of the point.

\begin{proposition}\label{prop:ordinary}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension five whose Gauss map has degree $72$, and suppose
that all singular points of $\Theta$ are ordinary. Then one of the
following holds.
\begin{itemize}
\item[(a)] $\Theta$ has exactly one singular point, of multiplicity
three, and $(A,\Theta)$ is the intermediate Jacobian of a smooth cubic
threefold.
\item[(b)] $\Theta$ has exactly $24$ singular points, all of
multiplicity two.
\end{itemize}
Let $\widetilde\Theta\to\Theta$ be the blow-up of the singular points,
with exceptional divisors $E_p$, and let $R$ be the ramification
divisor of the Gauss map $\widetilde\Theta\to\PP(V)$. Then
$R=6h+3\sum_pE_p$, and $R\cdot h^3$ equals $504$ in case (a) and $576$
in case (b).
\end{proposition}

\begin{proof}
Let $\mu\colon\widetilde A\to A$ be the blow-up of the singular
points, with exceptional divisors $F_p\cong\PP^4$, so that
$\widetilde\Theta=\mu^*\Theta-\sum m_pF_p$ is smooth and
$E_p=F_p|_{\widetilde\Theta}$ is the projectivized tangent cone. The
partial derivatives of the theta function vanish to the order $m_p-1$
at $p$, and their leading terms are the partial derivatives of the
equation of the tangent cone, which have no common zero on it. So the
Gauss map is a morphism on $\widetilde\Theta$, defined by
$h=\mu^*\theta-\sum(m_p-1)E_p$. From $F_p^5=1$ we get
$E_p^4=-m_p$, and therefore
\[
72=h^4=\theta^4-\sum_p m_p(m_p-1)^4=120-\sum_p m_p(m_p-1)^4 .
\]
The values of $m(m-1)^4$ are $2$, $48$, $324,\dots$, so there is
either one point with $m=3$ or there are $24$ points with $m=2$. In
the first case the theorem of Casalaina-Martin used in the proof of
Proposition~\ref{prop:ranktwo} applies, and the hyperelliptic
Jacobians are excluded as there. The canonical divisor of
$\widetilde A$ is $4\sum F_p$, so by adjunction
$K_{\widetilde\Theta}=\mu^*\theta+\sum(4-m_p)E_p=h+3\sum E_p$, and
$R=K_{\widetilde\Theta}+5h$. On $E_p$ the Gauss map is the Gauss map
of the tangent cone, which is birational onto the dual hypersurface,
of degree $m_p(m_p-1)^3$; so $E_p\cdot h^3$ is $24$ for a triple point
and $2$ for a double point.
\end{proof}

By Theorem~\ref{thm:main} a theta divisor as in case (b) does not
have the difference graph $\Gamma$; we do not know whether case (b)
occurs.

Suppose now that the difference graph is $\Gamma$. The number
$R\cdot h^3=504$ can be read off from the monodromy. For
$g\in\Pi$ let $\delta(g)$ be $72$ minus the number of cycles of $g$
on the roots. If $W_j$ are the components of the branch divisor in
$\PP(V)$, of degrees $d_j$, and $g_j$ generates the group of a general
point of a ramification component of $X$ over $W_j$, then the general
fibre over $W_j$ has $72-\delta(g_j)$ points, and
\[
R\cdot h^3=\sum_j d_j\,\delta(g_j).
\]
For a reflection $\delta=21$, and all other nontrivial elements of
$W(E_6)$ have $\delta\ge30$. The singular point is a point of order
two, the involution $-1$ fixes $E_p$ pointwise, and so the Gauss map
is ramified along $E_p$. Its image is the dual of the cubic
threefold, of degree $24$, and $504=24\cdot 21$: the branch divisor
is this dual hypersurface and nothing else, with the reflections as
monodromy, in agreement with Proposition~\ref{prop:cubic}.

\section{Three further structures}\label{sec:further}
This section collects three structures on the Galois closure of the
Gauss map of a theta divisor with the difference graph $\Gamma$,
which are derived from the additive form of the fibre alone. By
Theorem~\ref{thm:main} they are statements about the intermediate
Jacobians of cubic threefolds.

\subsection{Divisors where a root is contracted}
Let $h$ be the pull-back to $X$ of the hyperplane class of $\PP(V)$,
and $\theta$ the class of $\Theta$. The partial derivatives of a theta
function are sections of $\mathcal O_\Theta(\Theta)$ which define the
Gauss map and vanish exactly on the singular locus. Hence
\[
x_\alpha^*\theta=h+E_\alpha
\]
with an effective divisor $E_\alpha=E_{-\alpha}$ on $X$ whose support
is mapped into the singular locus of $\Theta$ by $x_\alpha$. As the
degree of the Gauss map is $72<120=\theta^5$, the divisors $E_\alpha$
are not zero. By the theorem of the cube, the class
$T(\lambda)=(\varphi(\lambda))^*\theta$ in the N\'eron--Severi group
of $X$ with rational coefficients is a quadratic function of
$\lambda$ in the root lattice.

\begin{proposition}\label{prop:pullback}
\begin{enumerate}
\item[(i)] If $\sum_\alpha c_\alpha\,\alpha\otimes\alpha=0$, the sum
over the $36$ pairs $\pm\alpha$, then
$\sum_\alpha c_\alpha(h+E_\alpha)\equiv0$. So the $36$ classes $h+E_\alpha$ span a space of dimension at most $21$.
\item[(ii)] For every weight $\lambda_i$
\[
z_i^*\theta\equiv 6h+\sum_{(\alpha,\lambda_i)=\pm1}E_\alpha
-\frac12\sum_{(\alpha,\lambda_i)=0}E_\alpha ,
\]
the sums over the $16$, respectively $20$, pairs $\pm\alpha$.
\item[(iii)] $M_i$ has rank two if and only if
$(z_i^*\theta)^3\cdot h=0$.
\item[(iv)] Let $\ell\subset\PP(V)$ be a general line, $\Gamma_\ell$
the closure of its inverse image in $\Theta$, and $C_\ell$ the curve
of degree $27$ over $\ell$ on which $z_1$ is defined. Then in
$H_2(A,\mathbb{Q})$
\[
(z_1)_*[C_\ell]=\tfrac94\,[\Gamma_\ell].
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is the fact that $T$ is quadratic and $T(\alpha)=h+E_\alpha$.
(ii) Let $A$ and $B$ be the sums of $\alpha\otimes\alpha$ over the
pairs with $(\alpha,\lambda_i)=\pm1$ and $=0$. Then $A+B=12$ times
the form, and $B$ is $8$ times the form on the orthogonal complement
of $\lambda_i$, since these $40$ roots form a system of type $D_5$.
With $(\lambda_i,\lambda_i)=\frac43$ this gives
$\lambda_i\otimes\lambda_i=\frac19A-\frac1{18}B$, and
$z_i=\varphi(3\lambda_i)$. (iii) The image of $z_i$ has dimension
less than three if and only if the image of the inverse image of a
general hyperplane of $\PP(V)$ has, because $h$ is the pull-back of an ample class under a generically finite map; and
$\theta$ is ample. (iv) is (ii) cut with $h^3$ on the level of
homology: for maps $f,g$ from a curve to $A$ the class of $f+g$ is
the sum of the classes of $f$ and $g$ and of a bilinear term, so the
class of $\varphi(\lambda)$ on the inverse image of $\ell$ in $X$ is
a quadratic form in $\lambda$ with values in $H_2(A,\mathbb{Q})$. On
the three weights of a triple with the sum zero and on the two
weights of a skew pair the relations $z_i+z_j+z_k=0$ and
$z_i-z_j=3(x_\alpha-\varepsilon)$ determine the bilinear terms, which by Theorem~\ref{thm:main} depend only on whether the two weights are skew or meet, and
$\sum_iz_i=0$ then gives the factor: the class of $z_i$ is six times
the class of $x_\alpha$ on $X$, and the two curves have the degrees
$27$ and $72$ over $\ell$.
\end{proof}

For the cubic threefold $E_\alpha$ is twice the divisor on which the
root $\alpha$ vanishes, that is $x_\alpha=\varepsilon$, and (iv) says
that the curve of the lines in the hyperplanes of a pencil has six
times the minimal class. This is the situation of the Prym--Tyurin
varieties of type $E_6$ of Kanev \cite{Ka} and of Alexeev, Donagi, Farkas, Izadi and Ortega \cite{ADFIO}: a covering of degree $27$ of the line with monodromy in
$W(E_6)$ and the correspondence of the meeting weights, of exponent
six. In general (ii) expresses the rank through intersection numbers
of the $36$ divisors $E_\alpha$, which play the role of the mirrors
of the covering $X\to\PP(V)$.

\subsection{Ramification}
\begin{lemma}\label{lem:inertia}
Let $g\in\Pi$ fix a point $\xi_0$ of $X$, and let $g$ act on the root
lattice by $\pm w$. Then $\varphi(\xi_0)$ vanishes on the image of
$\pm w-1$. Every element of $\Pi$ other than the identity moves at
least $42$ of the $72$ sheets, and exactly $42$ only if it is a
reflection $s_\gamma$ with the sign $+$.
\end{lemma}

\begin{proof}
$x_{g\alpha}(\xi_0)=x_\alpha(g\xi_0)=x_\alpha(\xi_0)$. The second
assertion is a property of $W(E_6)\times\{\pm1\}$: an element with
the sign $+$ which fixes more than $30$ roots fixes a subsystem of
rank at most five with more than $30$ roots, which is of type $D_5$,
and then it is the identity; if it fixes $30$ roots, these are the
roots orthogonal to a root $\gamma$. An element with the sign $-$
fixes the roots in the eigenspace of $w$ for $-1$, at most $24$.
\end{proof}

So the Gauss map of $\Theta$ has no simple branching: over a general
point of every component of the branch divisor at least $42$ sheets
are ramified.

\begin{proposition}\label{prop:reflection}
Let $R$ be a component of the ramification divisor of $X\to\PP(V)$ whose image $B$ is a hypersurface of $\PP(V)$, and suppose that the group of a general point of $R$ is generated by a reflection $s_\gamma$ with the sign $+$. Then
$x_\gamma=\varepsilon$ on $R$; the point $\varepsilon$ is a singular
point of $\Theta$, and every hyperplane in $B$ is a limit of tangent
hyperplanes of $\Theta$ at $\varepsilon$. Over a general point of $B$
the sheets $x_\gamma$ and $x_{-\gamma}$ meet at $\varepsilon$, the
$40$ sheets $x_\beta$ with $(\beta,\gamma)=\pm1$ meet in $20$ pairs,
and the $30$ sheets with $(\beta,\gamma)=0$ are not ramified.
\end{proposition}

\begin{proof}
The image of $s_\gamma-1$ is generated by $\gamma$, so
$\varphi(\gamma)=0$ on $R$ by Lemma~\ref{lem:inertia}. Hence the
closure of the graph of the Gauss map contains
$\{\varepsilon\}\times B$, which is impossible at a smooth point. The
rest is the cycle type of $s_\gamma$.
\end{proof}

\begin{proposition}\label{prop:wall}
In the situation of Proposition~\ref{prop:reflection} the tangent cone
of $\Theta$ at $\varepsilon$ contains the dual variety
$B^\vee\subset\PP(W)$ of $B$. In particular, if $B^\vee$ is not
contained in a quadric, then $(A,\Theta)$ is the intermediate Jacobian
of a smooth cubic threefold.
\end{proposition}

\begin{proof}
Near a general point of $R$ there are coordinates $(b,t)$ on $X$, with
$b\in B$, in which $s_\gamma$ is $t\mapsto-t$ and the map to $\PP(V)$
is $(b,t)\mapsto f(b,t^2)$. As $x_{-\gamma}=x_\gamma\circ s_\gamma$,
the map $x_\gamma-\varepsilon$ is odd in $t$:
$x_\gamma=\varepsilon+t^{2k+1}u(b)+\dots$ with $u\ne0$. The curves
$t\mapsto x_\gamma(b,t)$ lie in $\Theta$, so $u(b)$ lies in the
tangent cone. The sheet is conormal, $\langle f,dx_\gamma\rangle=0$.
The terms of lowest order in $t$ give
$\langle f(b,0),u(b)\rangle=0$ and
$\langle f(b,0),\partial_bu(b)\rangle=0$, hence also
$\langle\partial_bf(b,0),u(b)\rangle=0$. So $u(b)$ is the point of
$\PP(W)$ which corresponds to the tangent hyperplane of $B$ at $b$.
The last assertion follows from Proposition~\ref{prop:multeps} below.
\end{proof}

The hypothesis on the reflection can be weakened. By
Lemma~\ref{lem:inertia}, if the group of a general point of a
component $R$ contains an element $g$ such that the image of $g-1$
contains a root $\beta$, then $x_\beta=\varepsilon$ on $R$ and
$\varepsilon$ is a singular point of $\Theta$. Going through the $25$
classes of $W(E_6)$ with both signs one finds that this is the case for all elements other than the identity except those of four classes with the sign $+$ (with
$45$, $80$, $480$ and $1440$ elements, of the orders $2,3,3,6$) and
six classes with the sign $-$ (with $1$, $36$, $45$, $270$, $540$ and
$720$ elements). For the elements of nine of these ten classes a multiple of a root lies in the image, and one only gets a singular point which differs from $\varepsilon$ by a point of finite order; for the class with $45$ elements and the sign $-$ no multiple of a root lies in the image.

For the cubic threefold $Y$ this is the classical picture: $B$ is the
dual of $Y$, a tangent hyperplane section has a node, the six pairs
of a double six come together and a root vanishes. The roots
orthogonal to $\gamma$ form a system of type $A_5$, and the $20$
pairs correspond to the subsets with three elements of a set with
six elements; so on the wall the points of the fibre carry the
pattern of the Johnson graph $J(6,3)$, the one which belongs to the
Jacobians of dimension four in \cite{GR}.

\subsection{The point $\varepsilon$}
\begin{proposition}\label{prop:multeps}
Let $(A,\Theta)$ be as in Proposition~\ref{prop:additive}, of
dimension five. If $\Theta$ has multiplicity at least three at some
point, then $(A,\Theta)$ is the intermediate Jacobian of a smooth
cubic threefold. This holds in particular if $\varepsilon$ is a
singular point of $\Theta$ and an odd point of order two.
\end{proposition}

\begin{proof}
The first assertion is the theorem quoted before
Proposition~\ref{prop:ranktwo}, the hyperelliptic Jacobians being
excluded by the degree of the Gauss map. The multiplicity of a
symmetric theta divisor at a point of order two is odd or even with
the point.
\end{proof}

\subsection{The intersection numbers}
Suppose that every $x_\alpha$ maps the components of $E_\alpha$ to
points, as it does when $\Theta$ has isolated singularities. Then
$(h+E_\alpha)\cdot E_\alpha\equiv0$, and more generally
$T(\lambda+\alpha)\cdot E_\alpha\equiv T(\lambda)\cdot E_\alpha$,
because $\varphi(\alpha)$ is constant on the components of
$E_\alpha$. Together with Proposition~\ref{prop:pullback}(i) these are
linear relations between the intersection numbers of $h$ and the
$E_\alpha$ on $X$. One may average over $W(E_6)$ without changing the
number in Proposition~\ref{prop:pullback}(iii), since the monodromy is
transitive on the weights; then there are $23$ numbers, one for each
orbit of sets of at most four pairs $\pm\alpha$, and the relations
leave five of them free. They determine
\begin{gather*}
(x_\alpha^*\theta)^k\cdot h^{4-k}=h^4+h^3E_\alpha\quad(1\le k\le4),\\
(z_i^*\theta)\cdot h^3=6\,(h^4+h^3E_\alpha),\qquad
(z_i^*\theta)^2\cdot h^2=36\,(h^4+h^3E_\alpha),
\end{gather*}
where $h^3E_\alpha=\frac23h^4$ because $(x_\alpha^*\theta)^4=\frac{120}{72}h^4$, but not
$(z_i^*\theta)^3\cdot h$: the inequalities of Khovanskii and Teissier \cite[Section~1.6]{Laz}
for the nef classes $T(\lambda)$ and $h$ only give
\[
0\le(z_i^*\theta)^3\cdot h\le 360\,h^4,
\]
the upper bound being $\bigl((z_i^*\theta)^2h^2\bigr)^2/(z_i^*\theta)h^3$.
So the vanishing needs more than these relations and inequalities.

\part{Sums of two surfaces and a test on four sheets}\label{part:four}

\section{Statements and conventions}\label{sec:statements}

\begin{theorem}[Two rank tests on four sheets]\label{thm:foursheets}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian variety of dimension $g\ge5$. At one general hyperplane take the differentials of local inverse branches of the theta Gauss map in common coordinates. The following are equivalent.
\begin{enumerate}
\item $g=5$ and $(A,\Theta)$ is the intermediate Jacobian of a smooth cubic threefold.
\item There are four distinct sheets $x_0,x_1,x_2,x_3$ for which, writing $M=\sum_{i=0}^3 dx_i$, one has
\[
\rk M=\rk(3\,dx_0-M)=2 .
\]
\end{enumerate}
One may prescribe $x_0$ in advance and search only for the other three. In dimension five the test says equivalently that $(dx_0)^{-1}M/3$ is a rank-two idempotent.
\end{theorem}

The first derivatives at the selected four sheets suffice to check a proposed quadruple. Finding the quadruple may require searching the fibre. The direction is general in the algebraic sense: on a common splitting cover all ranks in the finite test attain their generic values simultaneously. This qualification rules out accidental rank drops at special directions. 

\subsection*{The route of the proof}
The proof, in Section~\ref{sec:fourproof}, uses Theorem~\ref{thm:twosurfaces} below and the computation of the ranks on Jacobians (Theorem~\ref{thm:jacranks}). It does not use Part~\ref{part:graph}, except for the classical description of the Gauss fibre of a cubic threefold in Section~\ref{sec:cubic}.

\begin{theorem}[Sums of two surfaces]\label{thm:twosurfaces}
Let $(A,\Th)$ be an indecomposable principally polarized abelian variety of dimension five. If $\Th=S+T$ for two irreducible surfaces, then $A$ is a Jacobian or the intermediate Jacobian of a smooth cubic threefold. More precisely, either $\Th$ has a curve summand or $T$ is a translate of $-S$. In the latter case $\Th$ has a triple point.
\end{theorem}

\subsection*{Conventions}
We may translate $\Th$ to be symmetric. Tangent spaces are translated to $W=T_0A$. A sheet is a local inverse of the Gauss map above a general point $[f]\in\PP(W^*)$. The map is dominant and generically finite. We use a smooth projective model $X$ of a finite Galois extension of the function field of $\PP(W^*)$ containing all branches under consideration, including the inverses of the addition map. Maps to $A$ extend to morphisms on $X$. We take a common dense open set for the finite list of generic differential ranks and equalities used below.

\section{The degree of an addition map}\label{sec:degree}

\begin{proposition}[The degree of the addition map]\label{lem:degree}
In dimension $g$, suppose $\Th=S+T$, with $S,T$ irreducible of positive dimensions $p,q$ and $p+q=n=g-1$. For a general sheet $x$, write its $m$ decompositions as $x=s_i+t_i$, $1\le i\le m$. Put $P_i=T_{s_i}S$ and $Q_i=T_{t_i}T$. Then
\[
 P_i\oplus Q_i=H=\ker f,\qquad
 P_i\cap Q_j\ne0\quad(i\ne j),\qquad m=\binom np.
\]
\end{proposition}
\begin{proof}
At a general point of the product the addition is locally biholomorphic onto the smooth locus. Using $dx$ to identify the tangent space of the cover with $H$, the differentials of $s_i,t_i$ are the two projections in $H=P_i\oplus Q_i$. In intrinsic Gauss coordinates these differentials, like those of all the branches here, are symmetric maps $H^*\to H$. Indeed $f\,ds_i=0$ and exterior differentiation gives $df\wedge ds_i=0$, which is the symmetry in the identification $T_{[f]}\PP(W^*)\simeq H^*$ after choosing a lift of $f$. In particular the kernel of each map is the annihilator of its image.

Consider the finite dimensional real span of all the differentials as global $W$-valued forms on $X$ and choose a positive definite inner product invariant under the finite Galois group, by averaging. In this inner product we write a morphism for its differential, hence constants disappear. The irreducibility of $S\times T$ makes the decompositions transitive over the Gauss base, and the stabilizer of $x$ is transitive on the $m$ decompositions of $x$. Thus $\ang{x}{s_i}$ is independent of $i$, and all theta sheets have the same norm.

If $P_i\cap Q_j=0$, the pair $(s_i,t_j)$ dominates $S\times T$ by the kernel description. Thus $y=s_i+t_j$ is general on $\Th$ with Gauss covector $[f]$, and is a sheet. But $y=x+s_i-s_j$ gives
\[
 \|x\|^2=\|y\|^2=\|x\|^2+\|s_i-s_j\|^2.
\]
Here $\ang{x}{s_i-s_j}=0$ because the stabilizer of $x$ permutes the $s_i$ transitively, and $\|y\|=\|x\|$ because $y$ is a sheet. The two $s$-maps then differ by a constant stabilizing $S$, hence stabilizing $\Th=S+T$. The principal polarization has trivial translation stabilizer, so $i=j$.

Let $E_i$ denote projection onto $P_i$ along $Q_i$. The rank-one endomorphisms $\Lambda^p E_i$ of $\Lambda^p H$ are idempotent and kill each other's images by the cross intersections. Thus $m\le\binom np$. The opposite inequality is Schreieder's bound for the degree \cite[Theorem~1]{SchD}, which applies because $\Theta$ has rational singularities \cite{EL}. It also follows from the next identity, which is used again below: the trace on forms gives
\begin{equation}
 \sum_i\Lambda^j E_i
 =m\frac{\binom pj}{\binom nj}\,\mathrm{id}_{\Lambda^j H}
 \quad(1\le j\le p).\label{eq:trace}
\end{equation}
Indeed the sum of the pullbacks of a constant $j$-form under the $s_i$ descends to a holomorphic form on a resolution of $\Th$, hence comes from a constant form on $A$ by Lemma~\ref{lem:descentcubic}, applied on a model which also splits the addition map. Here the quotient by the sheet stabilizer on the enlarged cover has function field $\C(\Th)$. To recall the argument, an invariant rational form descends by separability. It has no poles on a resolution because a pole in the normal differential persists under $z=t^e$ (order $-em+e-1<0$ for pole order $m\ge1$), as does a tangential pole. One uses a common resolution dominating the target resolution and works at generic points of divisors. The irreducible theta divisor has rational singularities by Ein and Lazarsfeld \cite{EL}. For $1\le j\le g-2$, the exact sequence of $\Th$ and Kodaira vanishing therefore identify $H^j(\mathcal O)$ on the resolution with that on $A$, and Hodge symmetry gives the assertion for forms. The resulting constant endomorphism of $\Lambda^jW$ preserves $\Lambda^j H$ for every general $H$, hence all $H$. Intersections give the Pl\"ucker lines of all $j$-planes, so it is scalar by irreducibility and spanning of the Grassmannian. Traces give \eqref{eq:trace}. Taking $j=p$ and applying to a nonzero vector of $\Lambda^pP_1$ proves equality.
\end{proof}

\subsection{A finite test for summands in arbitrary dimension}\label{ss:finitetest}

Translate $\Theta$ to be symmetric. Put $D$ for the degree of the Gauss map of $\Theta$, the number of sheets, $n=g-1$, $p+q=n$ with $p,q>0$, and $m=\binom np$. Denote by $\Lambda_\Theta$ the integer span of all sheet differentials on the common splitting model. We identify this lattice with its pullback to any further finite cover.

\begin{theorem}[Bounded denominators and finite detection]\label{thm:detection}
If $\Theta=S+T$ in dimensions $p,q$, every local decomposition $x=s+t$ over the general fibre satisfies
\[
             2m\,ds,\ 2m\,dt\ \in\Lambda_\Theta .
\]
More precisely, for any prescribed sheet $x$, a decomposition in dimensions $p,q$ exists if and only if there are integers $a_y$ indexed by the sheets with
\[
 \sum_y a_y=0,\qquad \sum_y |a_y|\le 2m^2 D,\qquad
 \rk Z=p,\qquad \rk(2m\,dx-Z)=q,
\]
where $Z=\sum_y a_y\,dy$.
All tests may be made at one general hyperplane. Every decomposition is obtained this way up to translation, allowing the choice of components under multiplication by $2m$.
\end{theorem}

\begin{proof}
Suppose first that the sum exists. Form a bipartite graph whose left and right vertices are respectively the $S$- and $T$-maps occurring in the decompositions of all sheets. Keep the two sides separate even for identical summands. Join $s$ to $t$ when $s+t$ is a sheet, labelling the edge by this sheet; then $ds+dt=dx$ is invertible onto $H$, so the images of $ds$ and $dt$ are complementary in $H$, and $(s,t)$ is one of the decompositions of this sheet. There are $mD$ edges. All maps and incidences are taken generically.

\paragraph{The same subspaces for every sheet.}
Fix a connected component $C$. For each sheet $x$, let $I_C(x)$ index its decompositions in $C$. In $\Lambda^p H$ put
\[
 V_C(x)=\bigoplus_{i\in I_C(x)}\Lambda^p P_i .
\]
The full list of lines $\Lambda^p P_i$ is a basis in the sense of Proposition~\ref{lem:degree}, with coordinate projections $\Lambda^p E_i$. For any left vertex $u$ in $C$, the line $\Lambda^p\im du$ lies in $V_C(x)$. Indeed, a nonzero $j$th coordinate means $\im du$ is transverse to $Q_j$. By symmetry of the differentials, $(u,t_j)$ then dominates $S\times T$, and $u+t_j$ is a sheet with the given Gauss direction. Hence $t_j$ lies in $C$. Conversely the lines for the left vertices of $C$ include all those defining $V_C(x)$. Their span is therefore exactly $V_C(x)$, independent of $x$.

It follows that $k=|I_C(x)|$ is positive and independent of $x$. It divides $m$ because the Galois group acts transitively on edges, hence on components, and permutes the sheets. The projector
\[
             F_C=\sum_{i\in I_C(x)}\Lambda^p E_i
\]
is also independent of $x$, being the projection onto this span along the other components.

\paragraph{Returning to the tangent space.}
For $B\in\operatorname{End}(H)$ write $B^{[p]}$ for its infinitesimal action on the exterior power, applying $B$ to one slot at a time and summing. For any rank-$p$ projection $E$,
\[
 \operatorname{tr}((\Lambda^p E) B^{[p]})=\operatorname{tr}(EB).
\]
In a basis adapted to $E$ both sides are the sum of the first $p$ diagonal entries of $B$. By nondegeneracy of the trace pairing, $R_C=\sum_{i\in I_C(x)}E_i$ is independent of the sheet. Thus
\[
 \sum_{i\in I_C(x)} ds_i=R_C\,dx,\qquad
 \sum_{j\in I_C(-x)} ds_j^{\,-}=-R_C\,dx ,
\]
where $s_j^{\,-}$ denotes the left term over $-x$. Only independence across sheets at the same direction is used. The operator may vary with the direction.

\paragraph{An integral formula.}
Fix a left vertex $s$ over $x$ in $C$. Adding the last two identities gives
\[
 2k\,ds=\sum_{i\in I_C(x)}(ds-ds_i)
            +\sum_{j\in I_C(-x)}(ds-ds_j^{\,-}).
\]
Each difference on the right telescopes along a simple path between left vertices in $C$. Two consecutive edges with common right endpoint give the difference of their sheet differentials. Thus each path gives an integer expression of coefficient sum zero and absolute coefficient sum at most $kD$, the number of edges in $C$. Multiplication by $m/k$ proves the claimed bound and the assertion for $ds$. The assertion for $dt$ follows from $dt=dx-ds$. In fact the denominator divides $2k$, and if the graph is connected it divides $m$ by \eqref{eq:trace} with $j=1$, subtracting the sum of the $ds_i$ from $m\,ds$.

\paragraph{Converse.}
For a successful test put $z=\sum_y a_y y$ on the splitting model. On an irreducible finite cover choose $s$ with $[2m]s=z$ and put $t=x-s$. Their image closures have dimensions $p,q$ by the ranks. Their sum contains $\Theta$ and has dimension at most $p+q$, hence equals $\Theta$. For the coefficients constructed from a given decomposition, $z-[2m]s$ is constant since its differential vanishes, so the original summands are recovered up to translation. Finally the list of integer tuples is finite, so all required generic ranks hold simultaneously on a common dense open set.
\end{proof}

\section{The two sixes}\label{sec:sixes}

We now take $p=q=2$, $n=4$. Assume $\Th$ has no curve summand. Otherwise Schreieder's theorem on curve summands \cite[Theorem~1]{Sch} applies. Each sheet has six decompositions and \eqref{eq:trace} gives, modulo constants,
\begin{equation}
 \sum_{i=1}^6s_i=3x,\qquad \sum_{i=1}^6t_i=3x.\label{eq:sums}
\end{equation}
Here and below the inner product is on global differentials, never on a single tangent space.

\begin{lemma}\label{lem:six}
The projective lines of the $P_i$ are pairwise skew, and so are those of the $Q_i$. Each $P_i$ meets precisely the five $Q_j$ with $j\ne i$ in a vector line.
\end{lemma}
\begin{proof}
The $P_i$ are distinct, since $P_i=P_j$ contradicts the cross intersections. Likewise for $Q_i$. The maps $ds_i-ds_j=dt_j-dt_i$ are invertible exactly when $P_i,P_j$ are complementary, and also exactly when $Q_i,Q_j$ are complementary. This follows from the image and kernel descriptions for symmetric maps of rank two.

If both intersections are nonzero, restrict to a general fibre of $s_i$ on the splitting model. Its tangent space identifies via $dx$ with $Q_i$. The ranks of $ds_j$ and $dt_j$ there are at most one since their kernels intersect $Q_i$ in $Q_j\cap Q_i$ and $P_j\cap Q_i$ respectively. Both ranks must be one since their sum has rank two. On a component through a general point the image of $t_i$ is dense in $T$, and $s_j,t_j$ have curve images. Hence $T$ is a translate of the sum of these curves, a contradiction. Finally $P_i=Q_j$ for $i\ne j$ would force $P_i$ to meet $Q_k$ for $k\notin\{i,j\}$ despite skewness within the second six.
\end{proof}

\begin{lemma}\label{lem:test}
For any two-plane $R\subset H$ other than the twelve displayed planes, some index $i$ has $R\cap P_i=R\cap Q_i=0$.
\end{lemma}
\begin{proof}
Choose Pl\"ucker vectors $p_i,q_i$ for these planes. They form dual bases under the wedge pairing on $\Lambda^2H$, up to scaling. If $R$ meets at least four $P_i$, its Pl\"ucker vector belongs to the span of at most two remaining $q_j$. A combination with both coefficients nonzero is not decomposable because those two planes are complementary. Thus $R$ is a $Q_j$. Interchange the roles for the other six. The only remaining way to fail the test is to meet three $P_i$ and the three complementary-index $Q_j$. Those three $Q_j$ are skew transversals of the three skew $P_i$. All transversals of three skew lines in $\PP^3$ form one ruling of a smooth quadric and are pairwise disjoint when distinct. This rules out that case.
\end{proof}

\section{The inner product test and inversion}\label{sec:inner}

Use all summand maps over all sheets, and normalize $\|x\|^2=1$. By \eqref{eq:sums} and transitivity,
\[
 \ang{x}{s_i}=\ang{x}{t_i}=1/2,\qquad
 \|s_i\|^2=\|t_i\|^2=r,\qquad
 \ang{s_i}{t_i}=c=1/2-r.
\]
Here $\|s_i\|^2=\|t_i\|^2$ because $\ang{x}{s_i}=\|s_i\|^2+c$ and $\ang{x}{t_i}=\|t_i\|^2+c$ by $x=s_i+t_i$. An \emph{$S$-map} is a map $X\to S$ whose tangent plane at a general point lies in $\ker f$. The $S$-maps are the points of the conormal variety of $S$ over the generic point of $\PP(W^*)$; this variety is irreducible, so they form one orbit of the Galois group, and each of them occurs in a decomposition of some sheet. The same holds for $T$. Any ordered pair of $S$-maps with complementary image planes has the same inner product $a$. Indeed, their joint map dominates $S\times S$ by symmetry of their differentials. On this open set $[f]$ is determined by the pair as the annihilator of the sum of the tangent planes. The corresponding rational map $S\times S\dashrightarrow\PP(W^*)$ is dominant and generically finite, and its generic points over the base form one Galois orbit by irreducibility. This applies to all such pairs because they are defined in a common normal extension. Likewise for $T\times T$ and $S\times T$. In particular, taking the inner product of \eqref{eq:sums} with $s_i$ or $t_i$ gives
\[
 \ang{s_i}{s_j}=\ang{t_i}{t_j}=a=(3/2-r)/5\quad(i\ne j).
\]
Every transverse mixed pair has inner product $c$. No transitivity on the nontransverse pairs is required.

For any $S$-map $u$ in the orbit, let $R=\im du$ and $h=\ang{x}{u}$. Then
\begin{equation}
\begin{array}{c|c|l}
 R & h & \text{reason} \\ \hline
 P_i & 1/2 & 3h=5a+(h-c) \\
 Q_i & (5c-a)/2 & 3h=5c+(h-a) \\
 \text{other} & a+c & \text{Lemma~\ref{lem:test} and }x=s_i+t_i .
\end{array}\label{eq:table}
\end{equation}
To spell out the first row, $u$ pairs to $a$ with the five $s_j$ for $j\ne i$ and to $c$ with $t_i$, so its pairing with $s_i$ is $h-c$. In the second row use the five $t_j$ and $s_i$ instead. The same table holds for $T$-maps with the planes interchanged. Now take $u$ in a decomposition of $-x$. Then $h=-1/2$, forcing either $r=2/3$ in the second row of \eqref{eq:table} or $r=13/12$ in the last.

\paragraph{Exclusion of $13/12$.}
Here $a=1/12$, $c=-7/12$. The second row would give $-3/2$, forbidden by Cauchy--Schwarz. Thus all summand maps of either kind have inner product $\pm1/2$ with any sheet. There is a sheet $y$ other than $x,-x$, since otherwise the trace of the pullbacks of constant two-forms would be twice the nonzero exterior square of $dx$, whereas it descends to zero on projective space. Distinct theta sheets cannot have the same differential, by the translation stabilizer. Writing $y$ as a sum gives $\ang{x}{y}\in\{-1,0,1\}$, necessarily zero.

But the six vectors $v_i=s_i-x/2$ have Gram matrix $I_6-\mathbf1\mathbf1^t/6$ by the values of $r,a$. Its operator norm is one. For a unit vector $y$ orthogonal to $x$ we obtain the contradiction
\[
 1\ \ge\ \sum_i|\ang{y}{v_i}|^2
 =\sum_i|\ang{y}{s_i}|^2=6/4 .
\]

\paragraph{The value $2/3$.}
Here $a=1/6$, $c=-1/6$. Every $S$-map $u$ above $-x$ has plane $Q_i$ for some $i$. Thus $\ang{u}{t_j}=c$ for $j\ne i$. Equation \eqref{eq:sums} yields
\[
 \ang{u}{t_i}=-3/2-5c=-2/3.
\]
Equality in Cauchy--Schwarz gives $du=-dt_i$, so $S$ is a translate of $-T$. This proves the difference reduction.

\section{An isotropic surface cannot give a double point}\label{sec:isotropic}

Suppose $\Th=e+S-S$ with $\Th$ symmetric. Then $2e=0$ by the translation stabilizer. The tangent cone at $e$ contains every general tangent plane $P_s=T_sS$, by translating $S$ through $e$. The planes span $W$: a covector killing them pulls back to zero on $S$ and hence on a power of $S-S$ under addition. These sums dominate $A$ since $S-S$ is ample. Thus $e$ is singular. For general $s,t$, $P_s\oplus P_t$ is the tangent hyperplane of $\Th$ at $e+s-t$, and these hyperplanes are dense in $\PP(W^*)$.

Assume a nonzero quadratic form $B$ vanishes on every $P_s$, writing $B$ also for its polarization. Its rank cannot be at most two, as the irreducible union closure of the planes would lie in a hyperplane. Let $K$ be its radical.

\paragraph{Rank three.}
Each plane meets $K$ in dimension at least one since the nondegenerate quotient has dimension three. For general $s,t$ the two intersection lines are independent by complementarity. Thus every general tangent hyperplane of $\Th$ contains $K$, impossible.

\paragraph{Ranks four and five.}
In rank four a general plane misses the one-dimensional radical by complementarity. Project to $W/K$ in rank four and take $W$ itself in rank five. In either case a local lift of $S$ gives an immersion $z$ in a flat space with nondegenerate symmetric form, with $B(z_i,z_j)=0$ for first derivatives in two local coordinates. Differentiation and permutation of the indices give
\[
 B(z_{ij},z_k)=0\quad\text{for all }i,j,k.
\]
Indeed this tensor is symmetric in the first two indices and changes sign when the first and the third are exchanged; so it is symmetric in the last two as well, hence totally symmetric, hence zero. Write $P=\langle z_1,z_2\rangle$. In rank four $P^\perp=P$, so the projected tangent plane is constant, contradicting spanning.

In rank five $P^\perp/P$ is a nondegenerate line. Write $z_{ij}\bmod P=b_{ij}n$ for a local unit generator. Differentiating $B(z_{11},z_2)=B(z_{12},z_2)=0$ in directions $2,1$ respectively and subtracting gives
\[
 B(z_{11},z_{22})=B(z_{12},z_{12}),\qquad b_{11}b_{22}=b_{12}^2.
\]
Consequently the differential of $s\mapsto P_s$ has rank at most one, since it sends $v$ to $b(v,-)n$ modulo $P$. A family of planes of dimension at most one is annihilated by at most a three-dimensional family of projective covectors, contradicting dominance of the theta Gauss map. This finishes the exclusion.

Thus the tangent cone of $\Th$ at the singular point $e$ is not a quadric, the multiplicity at $e$ is at least three, and it is three by \cite[Theorem~3]{CM}. Then \cite[Corollary~2.2.4]{CM} gives the two possibilities, a hyperelliptic Jacobian or a cubic intermediate Jacobian. This proves Theorem~\ref{thm:twosurfaces}.\qed

\section{Consequences for the lattice of the sheets}\label{sec:lattice}

Section~\ref{sec:isotropic} alone shows that a theta divisor of the form $e+S-S$ in dimension five, with an irreducible surface $S$, has no double point at $e$. In the case of a sum the known classification of summands on Jacobians and cubic intermediate Jacobians \cite{KrS} identifies the surfaces up to translation and sign. In particular, no minimal cohomology hypothesis was used to obtain the ambient classification.

A sufficient condition in dimension five for the hypothesis of Theorem~\ref{thm:twosurfaces} is the existence of a sheet $x$ and an element $l$ of the rational span of the differentials of the sheets with
\[
 \rk l=\rk(dx-l)=2.
\]
Indeed after clearing denominators the maps have surface images $S_0,T_0$ and $[N]\Th=S_0+T_0$ for an integer $N$ up to translation, by dimension. Choosing irreducible components of the inverse images under $[N]$ gives a sum of two surfaces contained in a finite union of translates of $\Th$ and of dimension four. Thus it equals one translate. Equivalently one can test whether $(dx)^{-1}l$ is a rank-two idempotent, since an endomorphism and its complement with ranks adding to four are complementary projections.

In particular, any expression of a sheet as a linear combination of two elements of rank two of this span, with rational coefficients, suffices, with no relation between the coefficients or the two orbits. Indeed the two terms must each have rank two since the sum has rank four. This covers both signs and arbitrary nonzero rational ratios. This argument alone does not establish the condition for an arbitrary single rank-two element.  On the other hand, it also shows that for any two given surface orbits of conormal points in dimension five, all ordered pairs of complementary tangent planes constitute a single orbit if nonempty, by dominance over the product. 

\section{All ranks on the three known types}\label{sec:ranks}
Here the coefficient space $\cV$ is the complex span of the global differentials of the theta sheets. We take the rank at a general base point for a \emph{fixed} coefficient vector $v$. Equivalently write $M(v)$ for the corresponding global vector-valued form and put
\[
 L_p:\operatorname{Sym}^p \cV\longrightarrow
 H^0(X,\Omega_X^p)\otimes\Lambda^pW,\qquad
 v^p\longmapsto M(v)^p=p!\,\Lambda^pM(v).
\]
Products wedge in both factors. The equations of rank less than $p$ are the cubics, quartics, or more generally degree-$p$ forms in $\im L_p^*$. They must vanish identically on the splitting model. 

\begin{theorem}[Ranks on a cubic threefold]\label{thm:cubicranks}
For the intermediate Jacobian of any smooth cubic threefold, identify $\cV$ with the complex reflection representation of $E_6$ by the sheet labels. In $\PP(\cV)=\PP^5$ the stratification by the generic rank, that is, by the rank at a general hyperplane of a combination with fixed coefficients, is as follows.
\begin{enumerate}
\item Rank at most two consists of the 27 minuscule weight directions, each of rank exactly two. The cubic equations define these points with reduced projective scheme structure.
\item Rank at most three is, set-theoretically, the union of the 45 projective lines spanned by the triples of weights of sum zero. On each such line just the three weights have rank two. All remaining points of $\PP^5$ have rank four.
\end{enumerate}
In particular a rank-two element on this variety always has a conjugate whose difference from it is a scalar multiple of a theta sheet.
\end{theorem}

\begin{proof}
Use the classical description of Section~\ref{sec:cubic}. Roots give rank four and weights give rank two, since their differentials are those of the lines on the Fano surface. The linear map from the reflection space to the differentials is nonzero and equivariant, hence injective. Normalize roots to have square length two. Denote the roots by $R$ and the 27 weights of one minuscule orbit by $D$. The root calculations below use the permutation action on six letters.

\paragraph{Cubic equations.}
The space $\operatorname{Sym}^3 \cV$ has dimension 56. The cubes of the weights span a 26-dimensional subspace of $\ker L_3$. To obtain the opposite bound, consider the map from the odd permutation space of the 72 roots sending an oriented root to $M(\alpha)^3$ with opposite signs on antipodes. The odd space splits as the reflection space and an irreducible of dimension 30. Indeed the stabilizer of a root has five orbits indexed by its inner product with the other root. The commutant on the odd part has dimension two, since an odd kernel has two free values, at inner products one and two. The reflection space occurs by linear evaluation.

The reflection summand maps to zero. In fact the fourth moment of the roots satisfies
\[
 \sum_{\alpha\in R}(\alpha,v)^4=18(v,v)^2.
\]
Polarizing gives $\sum_\alpha (u,\alpha)M(\alpha)^3$ proportional to $M(u)\sum_i M(e_i)^2$ for an orthonormal basis. The latter sum is invariant and vanishes by descent to projective space. Since each root has rank four, the map is nonzero. Hence $\rk L_3=30$, and its dual image consists of \emph{all} cubics vanishing on $D$.

In particular these equations include
\begin{equation}
 (v,\alpha)(v,\beta)(v,\alpha+\beta)=0
 \quad ((\alpha,\beta)=-1).\label{eq:rootcubics}
\end{equation}
Indeed all root evaluations on a minuscule weight belong to $\{0,1,-1\}$. To use a real chamber even for a complex $v$, take a real linear functional on $\C$ not vanishing on any nonzero root evaluation. Move its real evaluation vector into the closed dominant chamber. A positive root then evaluates nontrivially on $v$ precisely when its support meets the active simple nodes (those with nonzero evaluations). If two nodes are active, take a shortest path between two such nodes and split it into two nonempty segments separating them. Their sums are roots of inner product $-1$, contradicting \eqref{eq:rootcubics}. If one node is active and the highest root has coefficient at least two there, build the highest root by successive additions of simple roots through positive roots. The second occurrence of the active node contradicts \eqref{eq:rootcubics}. Thus only the two minuscule ends remain, giving opposite orbits and 27 projective points. At one such point the gradients of \eqref{eq:rootcubics} have rank five by the check below. Transitivity gives reducedness everywhere.

\paragraph{Quartic equations.}
Every quartic from $L_4^*$ vanishes to order at least two on $D$, since $M(\lambda)^3=0$ there. The space of such quartics has dimension at most 15 by the reflection argument below. To see that $L_4$ has rank at least 15, the even permutation space on the roots has commutant dimension three by the same orbit count. Its constituents have dimensions $1,20,15$: the squares of the roots span $\operatorname{Sym}^2 \cV$ of dimension 21, including its invariant line. The complement to these 21 dimensions is nonzero, so the commutant dimension forces the other two constituents to be irreducible and distinct. The map to $M(\alpha)^4$ kills the constants by descent and is nonzero, so $L_4$ has rank at least $15$. As the dual image lies in the space of the quartics singular on $D$, it is equal to this space, of dimension $15$.

For every four mutually orthogonal roots $\alpha_i$ the product $\prod_i(v,\alpha_i)$ belongs to this space. At most two evaluations on any weight are nonzero, by orthogonal projection and $\|\lambda\|^2=4/3<3/2$. The real chamber argument above reduces their common zeros to the nonempty sets of active nodes for which no four orthogonal roots all meet the active nodes. The only possibilities are a minuscule end or both minuscule ends, as checked below. The two end fundamental weights are $\lambda,-\mu$ with $\lambda,\mu\in D$ and $(\lambda,\mu)=-2/3$. They therefore span a line of a triple $\lambda+\mu+\nu=0$. Conversely every such line consists of rank at most three, since the two corresponding lines of the cubic surface meet and their vector planes span only three dimensions. The 45 triples give distinct lines: in the real weight plane of a triple all weights have the same norm, and a fourth weight in this plane would have the allowed pairings with the three. Equivalently the three pairings sum to zero and cannot all lie in $\{1/3,-2/3\}$ unless they are $1/3,1/3,-2/3$ in some order. In that case the squared norm of the orthogonal projection is $1/3$, strictly less than $4/3$ (the three weights form a tight frame of bound two on their plane). This also proves that no further weight lies on these complex projective lines, since all weights are real. Finally each weight has a skew neighbour in its orbit, giving the asserted sheet difference.
\end{proof}

\subsection{Root coordinates and the verifications for the cubics}\label{ss:rootcoord}

Number the chain $1,2,3,4,5$ with 6 attached at 3 and write $C$
for its Cartan matrix. Use $H=\{\sum x_i=0\}\subset\mathbb R^6$ (in this section $H$ denotes this space),
$u_i=e_i-\frac16\sum e_j$, and a perpendicular vector $h$ of
square two. Write $u_S=\sum_{i\in S}u_i$. The roots and one
weight orbit are
\[
 R=\{\pm h,\ e_i-e_j\ (i\ne j),\ u_S\pm h/2\ (|S|=3)\},
 \qquad D=\{-u_i-u_j\ (i<j),\ u_i\pm h/2\}.
\]
Indeed take simple roots $e_i-e_{i+1}$ and $h/2-u_{123}$,
where $123$ denotes the first triple. They have matrix $C$.
Permutations and the last reflection preserve these lists
by the intersection sizes of subsets. The half-triples are
obtained from the last root by permutations and negation,
and two complementary positive-height half-triples sum to
$h$ and have pairing $-1$. On weights the last reflection
takes $u_1-h/2$ to $-u_2-u_3$, and reflection in $h$ switches
heights. Thus the lists are single orbits of sizes 72 and 27.
The highest root $h$ has coefficients $(1,2,3,2,1,2)$.
Permutations already act transitively at each height among
roots, giving the asserted stabilizer orbits.

Let $J$ be the all-ones matrix and $A$ adjacency at weight
pairing $-2/3$. The Gram matrix of three times the pairings
is $3I+J-3A$. Its row sums are zero and its rank is six.
Its six nonzero eigenvalues are 18 by irreducibility and trace.
Thus $A$ has eigenvalues $10,-5,1$ with multiplicities
$1,6,20$. Cubing the entries of the scaled Gram matrix gives
$63I+J-9A$, of rank 26. At the first fundamental weight take
$\alpha=\alpha_1$ and $\beta$ the sum of simple roots along
each path from node 2 to a node of the remaining diagram,
including node 2. The five gradients in \eqref{eq:rootcubics} are these five
independent $\beta$ up to nonzero factors.

Every invariant quartic in $x+th$ is a multiple of the
squared norm. Invariance under permutations and reflection in
$h$ first leaves only $p_4,p_2^2,t^2p_2,t^4$, where $p_i=\sum x_j^i$.
The derivative along $u_{123}+h/2$ must vanish on
$t=-x_1-x_2-x_3$. Testing $(1,1,-2,0,0,0)$ at zero height kills
the $p_4$ coefficient. On that hyperplane $\partial p_2=-2t$
and $\partial t=1/2$, so only $(p_2+2t^2)^2$ remains.
Testing at $h$ gives $2\cdot16+40=72$, proving the fourth
moment identity. Its polarization pairs symmetric matrices by
a nonzero multiple of $2\operatorname{tr}(AB)+
\operatorname{tr}(A)\operatorname{tr}(B)$, proving the span
assertion.

\subsection{Quartics singular on the weights}\label{ss:doublequartics}

Let $\mathcal Q$ consist of quartics singular on $D$.
We prove that restriction to root pairs injects $\mathcal Q$
into the orthogonal complement of evaluations of quadratics.
Take the odd part under reflection in $h$. It is
$tC_3(x)+t^3L(x)$. At $u_i+h/2$ its value and height
derivative give $C_3(u_i)=L(u_i)=0$. Thus $L=0$ and the
horizontal derivatives give $dC_3(u_i)=0$. Pull $C_3$ back
by $y\mapsto\sum y_i u_i$. This kills all monomials with a
repeated index, so the pullback is
\[
 \sum_{|S|=3}c_S\prod_{i\in S}y_i,\qquad
 \sum_{S\supset\{i,j\}}c_S=0
\]
by translation invariance in the all-ones direction. In
particular $C_3(u_S)=c_S$ and $\sum_{S\ni i}c_S=0$.
If a quartic restricts to zero on roots, all these coefficients
vanish. Applying the argument at each root makes the quartic
invariant, hence zero since it vanishes on $D$.
For any quartic in $\mathcal Q$, its odd part pairs to zero
on roots with every quadratic: the odd quadratic is $tL_1(x)$
and the pairing is proportional to $\sum c_S L_1(u_S)=0$.
Hence the pairing functional on quadratics is invariant under
every reflection. Its value on the squared norm is zero since
the group average of the quartic is invariant and singular
on $D$. This proves $\dim\mathcal Q\le36-21=15$, as needed
with the lower bound in the proof.

\subsection{Orthogonal quadruples of roots}\label{ss:witnesses}

For each indicated node the following four positive roots are
pairwise orthogonal and all meet it. The strings are coordinates
in the simple basis, so checking only requires the Cartan
pairing (or the root list above).
\[
\begin{array}{c|cccc}
2&010000&111000&111101&012101\\
3&001000&011100&011001&001101\\
6&000001&012101&112111&122211
\end{array}
\]
Reverse the chain for node 4. There are $36\cdot15/4=135$
unordered orthogonal quadruples of root lines, since those
through $h$ correspond to perfect matchings on six letters. Each end can meet at most
two orthogonal roots. To exclude a quadruple covered by
both ends, note that the two end weights represent two
intersecting lines as in the proof above. The sum of their
vector planes has dimension three, so all the quartics from
$L_4^*$ vanish on their span. A product meeting the two ends
would restrict to a nonzero polynomial there. 

\begin{theorem}[Ranks on a Jacobian]\label{thm:jacranks}
On a nonhyperelliptic Jacobian put $n=g-1$, $m=2n$. In the standard coordinates of the canonical divisor, $\cV=\C^m/\C\mathbf1$, the generic rank is
\[
 \rk M(c)=\min\{n,\ m-\max_{a\in\C}\#\{i:c_i=a\}\}.
\]
On a hyperelliptic Jacobian it is the number of nonzero coordinates of $c\in\C^n$, the sheets being the sign vectors of length $n$.
\end{theorem}
\begin{proof}
In the first case write $M(c)=\sum c_i B_i$ where the $B_i$ are the rank-one Abel differentials of the labelled points of a general canonical section. They sum to zero, the monodromy is the full symmetric group by the uniform position theorem \cite[Chapter~III, \S1]{ACGH}, and an $n$-term sheet sum is invertible. Put $B_I=\prod_{i\in I}B_i$. For $1\le p\le n$ the map $e_I\mapsto B_I$ on the permutation space of $p$-subsets is nonzero and kills every incidence sum over $I$ containing a fixed $(p-1)$-subset, since $B_i^2=0$ and $\sum B_i=0$.

The quotient by these sums is irreducible. Indeed the commutant has dimension $p+1$ by intersection sizes. The incidence up map from level $j$ to $j+1$ is injective for $j<n$, since its adjoint down map satisfies $DU-UD=(m-2j)I$ there. Successive levels therefore give a strict invariant filtration of length $p+1$ counting the constants; the commutant dimension forces all factors to be irreducible and distinct.

If $M(c)^p=0$, the coefficient vector $(\prod_{i\in I}c_i)_I$ belongs to the incidence span. Alternating on $p$ disjoint pairs $(i_h,j_h)$ annihilates this span, as every $(p-1)$-subset misses a pair. Hence $\prod_h(c_{i_h}-c_{j_h})=0$. The maximum number of disjoint unequal pairs is $\min(n,m-b)$ where $b$ is the largest equal class. If $b>n$ match every outsider to the largest class; otherwise put equal values consecutively and match the first half to the second half in order. This gives the lower bound. Subtracting the most frequent value and using rank one gives the upper bound. In the hyperelliptic case the $n$ rank-one symmetric forms have invertible signed sum, so their image vectors form a basis and the formula follows by congruence.
\end{proof}

\section{Proof of the criterion by four sheets}\label{sec:fourproof}
\begin{proof}[Proof of Theorem~\ref{thm:foursheets}]
Each $dx_i$ identifies the tangent space of the Gauss base with the same hyperplane $H\subset T_0A$. Since $3\,dx_0$ is a sum of two rank-two maps, $g-1\le4$ and hence $g=5$. In this dimension the images of the two maps are complementary. Their sum after applying $(3\,dx_0)^{-1}$ is the identity, proving the idempotent formulation.

\paragraph{From a quadruple to a surface sum.}
On a common splitting model take the images $S,T$ of $z=\sum x_i$ and $3x_0-z$. These are irreducible surfaces by the two generic ranks. Their sum contains $[3]\Theta$ and has dimension at most four, so equals $[3]\Theta$. Choose irreducible components of $[3]^{-1}S$ and $[3]^{-1}T$. Their sum maps onto $[3]\Theta$, and hence is a four-dimensional irreducible subset of a finite union of translates of $\Theta$. Thus $\Theta$ is a sum of two surfaces after translation. Theorem~\ref{thm:twosurfaces} leaves the cubic and Jacobian cases.

\paragraph{Why the coefficient three excludes Jacobians.}
On a nonhyperelliptic Jacobian of genus five write a sheet by the indicator of a four-subset of the eight zeros of a general canonical differential. Coefficients are taken modulo the constant vector. By Theorem~\ref{thm:jacranks}, the coefficient vectors of $z$ and $3x_0-z$ can each be made supported on two positions by subtracting their respective most frequent integer values. Their sum represents three times a four-subset. Such a representative with support at most four must have exactly four nonzero entries, all $3$ or all $-3$. The two supports are consequently disjoint. In particular the eight raw coefficients of $z$ have total $8b\pm6$ for some integer $b$, impossible since the four indicators have total $16$.

In the hyperelliptic case each sheet is a sign vector of length four \cite[Section~10.2]{GR}. The sum of four sign vectors has only even coordinates. Subtracting it from three times a sign vector gives four odd coordinates, of rank four.

\paragraph{A quadruple on every smooth cubic.}
Use the classical Abel--Jacobi difference description of the theta divisor. At a general hyperplane section of the cubic threefold every ordered pair of skew lines on the section gives a sheet by subtraction of their Fano points. Recall that there are $432$ such pairs and the difference map has degree six. Write the section as the blowup of the plane at six points, with exceptional classes $E_i$, pullback of a line $h$, and $L_{ij}=h-E_i-E_j$. Use the four pairs with common first line $E_1$ and second lines
\[
                       E_2,\quad L_{23},\quad L_{24},\quad L_{56}
\]
in this order. These second lines are distinct and skew to $E_1$. Their Fano points are distinct, since the Albanese map of the Fano surface is an embedding \cite{CG,Be}, so the four differences are distinct. On the section
\[
    4E_1-E_2-L_{23}-L_{24}-L_{56}
        =3E_1-(3h-\textstyle\sum_{i=1}^6 E_i).
\]
The parenthesis is the hyperplane class. Its pushforward to the threefold is a complete intersection of two hyperplanes and is constant modulo rational equivalence as the section moves. Taking Abel--Jacobi differences with a fixed reference section and differentiating therefore gives $M=3\,dE_1$ and $3\,dx_0-M=-3\,dE_2$, where $dE_i$ denotes the differential of the moving Fano point. Both have rank two: the incidence of a line and a hyperplane containing it projects smoothly onto the Fano surface and is generically \'etale over the hyperplane base. The classical difference description and count are recalled in \cite[p.~6]{Kr0}; see also \cite{CG,Be}. Finally monodromy is transitive on the sheets by irreducibility of $\Theta$, so a successful marked sheet can be transported to any prescribed sheet.
\end{proof}

\begin{theorem}[Optimal support for a combination of rank two]\label{thm:support}
On a smooth cubic intermediate Jacobian no nonzero generic rank-two combination with fixed complex coefficients is supported on at most three sheets. In any four-sheet support giving rank two, the roots generate a subsystem of type $A_2+A_2$. In particular four is sharp for tests requiring such a combination.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:cubicranks} the span contains a minuscule weight $\lambda$. The root subsystem generated by reflections in the selected roots has the same span. Since it is a real span after restriction to real vectors, $\lambda$ is a weight of this subsystem, of square length $4/3$ for roots of square length two. For a simply laced root system of rank at most four the simple factors are $A_j$ with $j\le4$ and $D_4$. Without an $A_2$ factor the determinant of the Cartan matrix is prime to three, impossible by the inverse Gram matrix. With just one $A_2$ factor the other factors can only be $A_1$'s. An $A_2$ weight has squared norm $2(a^2+ab+b^2)/3$ for integers $a,b$, and an $A_1$ weight has squared norm $c^2/2$. Multiplying the proposed norm equality by six and reducing modulo three gives $(a-b)^2\equiv2\pmod3$, impossible. Thus two $A_2$ factors are necessary. Theorem~\ref{thm:foursheets} attains the bound.
\end{proof}

\section{The splittings of a sheet: why the coefficient is three}\label{sec:denominators}

Fix a sheet $x$. Let $\Lambda_\Theta$ be, as in Section~\ref{ss:finitetest}, the integral span of the sheet differentials as global forms on a common splitting model. A splitting is an ordered pair $(U,dx-U)$ with $U\in\Q\Lambda_\Theta$ and both terms of generic rank two. Its denominator is the smallest positive integer $m$ for which $mU\in\Lambda_\Theta$. The complementary term has the same denominator since $dx$ belongs to $\Lambda_\Theta$. Here equalities are identities of forms. 

\begin{theorem}[The denominator of a splitting]\label{thm:denominator}
For an indecomposable principally polarized abelian variety of dimension $g\ge5$ the nonempty possibilities are exactly as follows, counting ordered splittings of one fixed sheet.
\[
 \begin{array}{l|cc}
 &\text{splittings}&\text{denominator}\\ \hline
 \text{hyperelliptic Jacobian of genus five}&6&2\\
 \text{nonhyperelliptic Jacobian of genus five}&12&2\\
 \text{intermediate Jacobian of a smooth cubic threefold}&12&3
 \end{array}
\]
In the cubic case each of the twelve is realized by the test of Theorem~\ref{thm:foursheets} with $x_0=x$, taking $U=M/3$. In the cubic case no fixed complex linear combination of fewer than four sheets can equal a term of one of these splittings.
\end{theorem}

\begin{proof}
As before $g=5$ is forced. The lifting argument of Theorem~\ref{thm:foursheets} works with $m$ in place of three and any integral expression for $mU$, so Theorem~\ref{thm:twosurfaces} exhausts the ambient possibilities.

\paragraph{Jacobians.}
In the nonhyperelliptic case the coefficient lattice on the eight canonical points is generated by indicators of four-subsets modulo constants. These generate precisely the integer vectors of total divisible by four, modulo the all-ones vector: differences give all coordinate differences. There are no other relations since a relation and its transposition force equality of any two coefficients. As in the proof of Theorem~\ref{thm:foursheets}, the two terms must be supported on disjoint pairs. They partition either the chosen four-subset, with coefficients $+1$, or its complement, with coefficients $-1$. All twelve first terms are distinct, each has rank two by independence of any four point maps, and their totals $\pm2$ give denominator two. For a hyperelliptic curve the sign vectors generate precisely the integer vectors of common parity, since differences give twice each coordinate vector. Splitting the four signed positions into two pairs gives six choices, all of denominator two.

\paragraph{A bound from a single addition map.}
For any splitting, the orbit of $U$ under the stabilizer of $x$ has size at most six. Indeed take a map $z$ with differential $mU$. After a finite extension choose $s$ with $[m]s=z$ and put $t=x-s$. Their images are irreducible surfaces by the ranks and their sum is $\Theta$ by dominance of $x$. Every conjugate fixing $x$ gives a decomposition using these same two surfaces. There are exactly six by Proposition~\ref{lem:degree}. This bounds the differential orbit too, since every automorphism of the original normal extension fixing $x$ lifts to a common normal closure. 

\paragraph{Six coordinates on a cubic.}
Retain the plane model of a general section. Write $H=3h-\sum E_i$ for its hyperplane class (in this proof $H$ denotes this class, not the hyperplane $\ker f$) and $Q_i=2h-\sum_{j\ne i}E_j$. Choose the sheet corresponding to the difference
\[
              \alpha=\sum E_i-2h=E_i-Q_i\qquad(1\le i\le6).
\]
These differences give the same point by rational equivalence, up to the common choice of translation of $\Theta$. Sheet transitivity permits this choice. Work in the rational Picard group modulo $H$, with Abel--Jacobi differentiation understood by subtracting a fixed reference cycle of the same degree. The class $H$ differentiates to zero. The classes of the six $E_i$ give a basis of this quotient, and $\sum E_i-3\alpha=2H$, giving $\sum E_i=3\alpha$ in it. Their differentials $u_i$ are independent as global forms over $\C$. Indeed the line monodromy on the sections is $W(E_6)$ \cite[Theorem~9 and its proof]{Kr0}, hence contains all six-letter permutations of the exceptional curves, fixing $\alpha$. The sum is $3dx\ne0$ and the differences $u_i-u_j$ are differentials of sheets from skew pairs, hence nonzero. Subtracting a transposed relation makes all coefficients equal and proves independence.

The sheet lattice identifies with the integral lattice perpendicular to $H$ for the intersection form. Every sheet comes from a skew difference. Conversely the differences $E_i-E_j$ and the class $h-E_1-E_2-E_3=L_{12}-E_3$ are skew differences and generate the entire perpendicular lattice: first cancel the coefficient of $h$, then the exceptional coefficients sum to zero. The degree-zero representative of $u_i$ is $E_i-H/3$, so its denominator is exactly three. Also $u_i$ and $dx-u_i=-dQ_i$ both have rank two.

\paragraph{Exhaustion.}
In the six coordinates the stabilizer contains $S_6$. A nonconstant coefficient tuple with orbit size at most six has five equal entries, since the next smallest multinomial index is fifteen. A constant tuple would give a multiple of $dx$. Hence $U$ lies in the span of $u_i$ and $dx-u_i$ for some $i$. These two maps have complementary images and complementary kernels since their sum is invertible onto the Gauss hyperplane. A combination with both coefficients nonzero has rank four. Applying this also to $dx-U$ leaves precisely $u_i$ and $dx-u_i$. Independence shows that the twelve choices are distinct.

The quadruple constructed in Theorem~\ref{thm:foursheets} gives one first term of the form $dE$ for a line in a skew presentation $x=E-F$. Transport it to the above marking. There are exactly six skew presentations by the degree-six difference formula, already accounted for by $E_i-Q_i$. The permutations of the six indices thus give every $u_i$ as first term. Starting instead at the opposite sheet, using the reversed pair and then negating the entire quadruple, gives every $-dQ_i$. Here one can prescribe the first ordered skew pair in the plane construction, since the monodromy on ordered skew pairs is transitive by irreducibility of the product of Fano surfaces and the difference diagram.

\paragraph{Support.}
Change sign on the intersection pairing of $H^\perp$, so roots have squared length two. Every first term has squared length $4/3$ and pairs integrally with the root lattice. If it were in the complex span of at most three roots, it would lie in their real span, hence in the weight lattice of the subsystem generated by their reflections. The simply laced systems of rank at most three are products of $A_j$'s. Without $A_2$ the Cartan determinant is prime to three. With $A_2$ the norm would give
\[
             8=4(a^2+ab+b^2)+3c^2
\]
for integers $a,b,c$, with $c=0$ if there is no $A_1$ factor. Reduction modulo three would give $(a-b)^2\equiv2$, impossible. This proves the stated support bound.
\end{proof}

\paragraph{All geometric splittings.}
Theorem~\ref{thm:detection} shows that every actual decomposition into two surfaces gives a splitting in the table, without any rationality assumption on its two terms. Conversely every entry comes from an actual decomposition by the lifting argument. Equality of differentials on a common cover means equality of maps up to translation. Thus on a Jacobian the summands are, up to translation, both $W_2$ or both $-W_2$, where $W_2$ is the image of the second symmetric power of the curve. Indeed each permitted pair of point sums ranges densely over $W_2$ or its negative by its rank, and in the hyperelliptic case these agree up to translation. On a cubic the ordered summands are the Fano surface and its negative in either order. This recovers the surface cases of Kr\"amer's classification \cite[Theorems~1.1 and~1.2]{KrS} by a differential argument. The counts in the table are for a fixed sheet and distinguish the local decompositions.

\paragraph{Ten triples per projection.}
For the first term $u_i$ and prescribed root $\alpha$, the other three roots must sum to
$3E_i-H-\alpha=3E_i-h$. The roots are exactly the coordinate differences $E_j-E_k$, the two signs of $E_j+E_k+E_l-h$ for distinct indices, and $\pm\alpha$. Indeed these are the $72$ distinct skew differences, by direct subtraction of the line classes. Each has $E_i$ coefficient at most one, so all three must attain one. The only root with $h$ coefficient $-2$ among these is the already prescribed $\alpha$. Thus the triple must consist of
\[
 E_i-E_j,\qquad E_i-E_k,\qquad E_i+E_j+E_k-h .
\]
There are $\binom52=10$ choices. The same count holds for $-dQ_i$ by reversing the pair and applying monodromy on ordered skew pairs. Hence exactly $120$ unordered triples complete each prescribed sheet.

\begin{remark}[Relation to the full fibre]\label{rem:fullfibre}
By Theorem~\ref{thm:denominator}, a quadruple on a cubic
threefold which passes the test with the marked sheet $x_0$ has
$M=3\lambda$ for one of twelve oriented weights $\lambda$, and by the
count of the ten triples above each prescribed
sheet is completed by exactly $120$ unordered triples. Each of the
four roots $\alpha$ of such a quadruple pairs to one with $\lambda$,
so $\lambda-\alpha$ is the reflection of $\lambda$ and is again a
weight. Thus every marking of the quadruple passes the second test,
and there are $120\cdot72/4=2160$ successful unordered quadruples.
\end{remark}

\paragraph{A finite recovery statement.}
Thus at a general direction on a cubic, fixing one sheet and running the four-sheet test recovers exactly twelve distinct operators $(dx)^{-1}U$. The projectivizations of their image planes, transported by $dx$, give the two rows of six lines in the corresponding double six by the tangent bundle theorem of Clemens and Griffiths \cite{CG}, recalled in \cite{Rou}. Pairing each projection with its complement records which opposite-row lines are skew. This recovers the twelve lines without a prior labelling of the fibre. The finite set of distinct operators remains distinct at a general point since unequal global forms agree only on proper closed sets.

These twelve lines already determine the cubic surface cut out by the hyperplane. Indeed another independent cubic containing them would cut on that smooth surface a curve of degree nine containing twelve distinct lines, by B\'ezout. Hence at four distinct general directions, one prescribed sheet per direction and the successful triples completing it suffice to recover the embedded cubic threefold. To see this, restrict any candidate equation to each hyperplane. It is a scalar multiple of the true equation there, allowing scalar zero. The scalars agree by restriction to the pairwise intersections, where the true equation is not identically zero. Subtraction leaves a cubic divisible by four distinct linear forms, necessarily zero.

\end{document}